%% file: main.tex
\documentclass[11pt,a4paper]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper]{geometry}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={When are cuts sharp for three Gaussian sensors?},pdfauthor={Haibo Lu}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\K}{\mathbb K}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cF}{\mathcal F}
\newcommand{\cI}{\mathcal I}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\cU}{\mathcal U}
\newcommand{\cmin}{\cC_{\min}}
\newcommand{\grid}{\mathsf{G}}
\newcommand{\cX}{\mathcal X}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\all}{[3]}

\newcommand{\dimq}{\dim_{\Q}}
\newcommand{\mi}[1]{\lVert #1\rVert_\infty}
\newcommand{\rnd}[1]{[#1]_b}
\newcommand{\para}[1]{\par\noindent\textbf{#1.}\enspace}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\supp}{supp}
\title[Cut bounds for three Gaussian sensors]{When are cuts sharp for three Gaussian sensors?}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{}
\begin{document}
\begin{abstract}
Three sensors observe one sample of jointly Gaussian vectors and send separate nonempty binary prefix words without feedback. To estimate a linear function with root mean squared error at most $2^{-b}$, we seek expected word lengths $R_i\le a_i b+o(b)$. Cut bounds constrain $a$ to a polyhedron. We prove that an eight-variable linear program decides attainability at every coordinatewise minimal point, allowing singular observations and private randomization. This determines when cuts give the entire region and when they give the optimum at specified nonnegative prices. Every budget accepted by the program admits deterministic codes, with $R_i\le a_i b+O(1)$ for algebraic data. For readings $X,Y,X+Y$ with $(X,Y)$ nonsingular and target $X+\Gamma Y$ with $\Gamma,\Gamma-I$ invertible, the cuts give the entire region exactly when every eigenspace at a rational eigenvalue of $\Gamma$ has dimension at most half that of $X$.
\end{abstract}
\maketitle
\input{sections/intro}
\input{sections/model}
\input{sections/outer}
\input{sections/codes}
\input{sections/entropy}
\input{sections/weights}
\input{sections/vertex}
\input{sections/local}
\input{sections/prices}
\input{sections/algebraic}
\appendix
\input{sections/auxiliary}
\input{sections/interval}
\input{sections/quant}
\input{sections/references}

\end{document}

%% file: sections/intro.tex
\section{Introduction}

Consider a controller that needs one linear function of three sensor readings. Each sensor sends a binary word without hearing from the other sensors or the controller. What expected lengths suffice to approximate the desired function to root mean squared error $2^{-b}$? Even when the readings are Gaussian, the answer depends on the exact linear relations among them. Such relations arise in the networked control model of Li, Tanaka and Kim \cite[Section~II]{LTK}, which allows singular, correlated sensor noise.

Suppose a decoder is given the readings outside a set $S$ of sensors. If the desired function can still vary in $r(S)$ independent directions, the sensors in $S$ must send at least $r(S)b-O(1)$ bits in total on average. We call the inequalities
\[
               \sum_{i\in S} a_i\ge r(S)
                  \qquad(\varnothing\ne S\subseteq\{1,2,3\})
\]
the cut bounds on the leading length coefficients $a_i$. For which budgets satisfying the seven inequalities can the decoder attain the required accuracy from the words alone?

Theorem~\ref{th:main} gives a necessary and sufficient test at every coordinatewise minimal point of the cut region, including points between vertices. The test is a linear program in eight nonnegative weights, with constraints involving minimum ranks of matrix pencils over rational directions. A minimal point that fails the test cannot be attained by randomized prefix policies even along a subsequence of precisions. Deterministic codes attain every budget that passes, with bounded additive overhead for algebraic data.

By Corollary~\ref{cor:prices}, the cuts describe the whole region exactly when every vertex passes. At given nonnegative prices, the cut prediction is sharp exactly when some point on the minimizing face passes. Otherwise the gap grows at least linearly in $b$. Exact real algebraic descriptions of the support, target map and prices suffice for both tests.

For a nonsingular Gaussian pair $(X,Y)$ in $\R^m\times\R^m$, take the readings and target
\[
                X,\quad Y,\quad X+Y,
                    \qquad X+\Gamma Y ,
\]
where $\Gamma$ and $\Gamma-I$ are invertible. The cuts require $m$ units from each pair, so the minimum sum they predict is $3m/2$. We prove in Corollary~\ref{cor:spectrum} that the cuts describe the entire region exactly when
\[
                \dim\ker(\Gamma-tI)\le m/2\qquad(t\in\Q).
\]
The same condition characterizes attainment of the sum $3m/2$. For $m=1$ it says that $\Gamma$ is irrational. Thus $\Gamma=2$ fails the test but $\Gamma=2+\sqrt{2}/n$ passes for every positive integer $n$. For $\Gamma=\diag(2,3,4)$, coding across coordinates attains $9/2$. Changing the diagonal to $(2,2,3)$ preserves all seven cut ranks and raises the optimal sum coefficient to $5$. We determine the entire region in this case by comparing inputs with identical words, adapting Sun's finite-field argument \cite[Theorem~4]{Sun} to real data and mean squared error.

\para{Information bounds and actual words}
For one decision the directed information in \cite[Theorem~1]{LTK} reduces to mutual information between the readings in $S$ and the action given the outside readings. For two encoders, conditioning on the other word can strengthen the bound \cite[Remark~1]{LTK}. On each cut we consider the information between its readings and the estimate given the outside readings or the actual outside words. Both quantities are at least $r(S)b-O(1)$. One sequence of policies with finite expected lengths attains $r(S)b+O(1)$ for both on all seven cuts. For either conditioning and prices $p_i\ge0$, optimizing over weights $\alpha_S\ge0$ with $\sum_{S\ni i}\alpha_S\le p_i$ gives the cut prediction to first order by \eqref{eq:dualinfo}. At unit prices both diagonals give coefficient $3$ in the nested bound \cite[eq.~(9)]{LTK} and $9/2$ after optimization over all cuts. Only the first attains $9/2$ in expected word lengths.

When the joint readings determine the state linearly at each time, Li, Tanaka and Kim \cite[eq.~(9), Theorem~2]{LTK} give a sufficient linear class for their nested, observation-conditioned objective. Of $k$ sensors, the first $k-1$ use real linear maps of their respective observation histories. The last uses a linear function of its current reading plus independent Gaussian noise. The action is the sum of these signals and a linear function of past actions. In the single-encoder problem of Li and Kim \cite[eq.~(7), Definition~1 and Theorem~1]{LK}, a noisy linear signal from the encoder's observation history suffices. The controller also uses its own side information. Neither information optimization charges a binary representation of those real signals.

\para{Relation to distributed computation}
Krithivasan and Pradhan give lattice inner bounds for computing a linear combination of jointly Gaussian sources, first for two sources \cite[Theorem~3.1]{KP} and then for any number \cite[Section~4.2, Theorem~4.1]{KP}. Their rates are log alphabet sizes divided by the block length for independent samples \cite[Definition~3.1]{KP}. Misra, Goyal and Varshney \cite[Theorem~9]{MGV} study high-resolution functional scalar quantization under smoothness assumptions. We keep the dimension fixed, use one sample and impose no geometric regularity on the encoding cells.

The scalar example has a close finite-field precedent in Sun \cite[Theorems~2--7]{Sun}. The three scalar readings and the target correspond to four lines. Their cross-ratio affects cut attainment, and encoding over a smaller field can improve on linear coding over the given field. For the vanishing-error converse, Sun proves bounds for repeated addition and reflection \cite[Appendix~A.2, Lemma~1, (23)]{Sun} and applies them conditionally in \cite[Appendix~A.4]{Sun}. Proposition~\ref{prop:quant} gives a quantitative bound in the real vector problem in terms of the eigenspace dimension and the three pairwise slacks. Sun also studies the generic symmetric sum rate over growing finite fields \cite[Theorem~1]{SunGeo}. We adapt Sun's description by linear relations among the readings and target, and his covering by translates of local uncertainty sets \cite[eq.~(5), Lemma~1 and Appendix~A.2]{SunGeo}. Here the matrices are fixed and real, the dimensions and prices may differ across sensors, and the converse must allow errors on rare events.

\para{Idea of the proof}
At a minimal point, cuts with equality cover the sensors. Varying the inputs on such a cut to fill the available target directions uses its entire entropy budget. We add small independent perturbations to a random Gaussian center. For perturbations that leave the target fixed, the words on the cut then have only $o(b)$ bits of entropy given the other words, the center and the private seeds.

If only singleton cuts are tight among nonempty cuts, we recover linear reports directly. When a larger cut is tight, we compare several translated inputs at once. The resulting local uncertainties have entropy that does not increase to first order on adding independent copies. We combine these uncertainties even when only some sensors can read a shared coordinate separately. A dimension formula for sums and intersections yields seven weights indexed by nonempty sensor subsets and an eighth for two directions and their sum. This pattern also occurs in the classical decomposition of three subspaces \cite[Theorem~1.1]{EW}.

Beyond minimal points the program can miss attainable budgets. The interior point in \eqref{eq:thirteen} fails the test, yet a prefix code attains it with uniform accuracy. The general region when cuts fail remains undetermined here.

\para{Organization}
Section~\ref{sec:model} gives the criterion, relates it to control and proves two further lower bounds. Section~\ref{sec:codes} constructs codes for arbitrary real data. Sections~\ref{sec:entropy} and~\ref{sec:weights} derive the rank inequalities from conditional entropy. For the minimal-point converse, Section~\ref{sec:vertex} treats the tight cuts and completes the singleton case in Section~\ref{sec:singletons}. Section~\ref{sec:local} handles the remaining minimal points. Section~\ref{sec:prices} gives a separate argument for zero prices and for zero or full budgets. Section~\ref{sec:algebraic} treats exact linear coding over the rationals and its implementation on one real input. The appendices prove two auxiliary entropy statements, reduce the program to an interval test and quantify the cost of a rational eigenvalue.

\para{Conventions and notation}
All logarithms and entropies are in bits. Put $\all=\{1,2,3\}$, $\bar S=\all\setminus S$ and $a(S)=\sum_{i\in S}a_i$ for any vector $a$ indexed by the sensors. A subscript $S$ selects the blocks indexed by $S$. The symbols $\dim$ and $\rank$ refer to real spaces unless a field is specified. We use $\mi{\cdot}$ for the maximum norm and $\|\cdot\|$ for the Euclidean norm. Where an arXiv version is listed, citation locators refer to that version.\par

%% file: sections/model.tex
\section{Rates and the rank criterion}\label{sec:model}

We begin with a linear target. Completing the square in a one-step control problem will then give exactly this estimation problem with a fixed quadratic error norm.

\subsection{The operational region}
Let $x=(x_1,x_2,x_3)$ be centered Gaussian with support a linear subspace $\cX$ of $W=\bigoplus_{i=1}^3 W_i$, where $W_i=\R^{m_i}$. We discard linearly redundant coordinates within each reading, so $\pr_i\cX=W_i$. This permits $m_i=0$. The target is $v=F x$, with $F:\cX\to\R^s$ linear and onto. Redundant target coordinates can be restored by a fixed linear map.

Before sampling, all terminals know the precision $b$ and each sensor's alphabet, an at most countable prefix-free set of nonempty finite binary words. These alphabets are part of the policy and may vary with $b$. Sensor $i$ sees only $x_i$ and sends one word $M_i$ from its set. The decoder receives all three words and outputs $\hat v$. The conditional law given $x$ has the form
\begin{equation}\label{eq:policy}
     \prod_{i=1}^3 \kappa_i(d\omega_i\mid x_i)\ q(d\hat v\mid \omega_1,\omega_2,\omega_3).
\end{equation}
We realize the kernels using private random seeds, mutually independent and independent of $x$. No encoder receives feedback. All maps and kernels are measurable. Write $R_i=\E\ell(M_i)<\infty$ for expected word lengths.

\begin{definition}\label{def:regions}
At precision $b$ require $\E\|\hat v-v\|^2\le 2^{-2b}$. A nonnegative vector $a$ belongs to $\cR$ if there are policies at every sufficiently large $b$ with
\begin{equation}\label{eq:rates}
                   R_i\le a_i b+o(b)\qquad(i\in\all).
\end{equation}
Write $\cR_{\rm seq}$ for the region obtained by requiring such policies only along some sequence $b\to\infty$. With
\[
  \cX_S=\{x\in\cX:x_{\bar S}=0\},\qquad r(S)=\dim F\cX_S,
\]
define the cut region $\cC=\{a\in\R^3:a(S)\ge r(S)\text{ for all }S\subseteq\all\}$. A point $a\in\cC$ is \emph{minimal} if $a'\in\cC$ and $a'\le a$ coordinatewise imply $a'=a$. Write $\cmin$ for all such points.
\end{definition}

The singleton bounds include nonnegativity. A cut $S$ is \emph{tight} at $a$ if $a(S)=r(S)$. A point of $\cC$ is minimal precisely when its tight cuts cover $\all$. Indeed a coordinate outside their union can be reduced slightly, and a coordinate inside it cannot be reduced without increasing another. Every vertex is minimal since its tight incidence rows span $\R^3$. Replacing the error norm by an equivalent norm changes the required $b$ by at most a constant. Thus the two leading regions, and the property of having $O(1)$ in place of $o(b)$, are unchanged. We may take $b$ integral, rounding up for constructions and down for converses.

\subsection{Quadratic control and information inequalities}
In the model of \cite[Section~II]{LTK} with one decision, let the state be $\xi$, the next state $G\xi+Hu+w$ and the raw observations $C_i\xi+\eta_i$. The state, $w$ and the joint vector of sensor noises are independent centered Gaussians. The state covariance is positive definite and the noise covariances may be singular. We use the local coordinates $x_i$ of the observations. To realize the kernels in \cite[eqs.~(3)--(4)]{LTK}, we draw the vector of all private seeds, including the decoder's, independently of $(\xi,w,\eta_1,\eta_2,\eta_3)$. For $Q,R\succ0$ the cost is
\[
 J=\E\big[\|Q^{1/2}(G\xi+Hu+w)\|^2+\|R^{1/2}u\|^2\big].
\]
Put $K=R+H^\top QH$ and $u_0=-K^{-1}H^\top QG\,\E[\xi\mid x]$. Then
\begin{equation}\label{eq:lqg}
          J-J(u_0)=\E\|K^{1/2}(u-u_0)\|^2.
\end{equation}
Indeed, given $x$ and the private seeds, the action is fixed and the conditional means of $\xi$ and $w$ are $\E[\xi\mid x]$ and zero. Thus the linear term in $u-u_0$ vanishes in conditional expectation. Gaussian regression gives a linear $u_0$ on $\cX$. In orthonormal coordinates of the range of $K^{1/2}u_0$ we take this vector as $v$. Projecting $K^{1/2}u$ to that range reduces error, and any estimate in the range gives an action. Quantizing the observations arbitrarily finely gives finite expected lengths at each precision, so $J(u_0)$ is the infimum over prefix policies. Conversely one can realize any such target by mapping a nonsingular Gaussian state linearly onto $\cX$ with the prescribed law, using noiseless readings and $w=0$. Embed the target isometrically in the state space, take $H=Q=R=I$ and set $G\xi=-\sqrt{2}\,v$. Then $K^{1/2}u_0=v$.

For each policy we compare the choices of conditioning in \cite[Theorem~1 and Remark~1]{LTK}, extending the two-encoder comparison to all seven cuts. Put
\[
 I_S^{\rm obs}=I(x_S;\hat v\mid x_{\bar S}),\qquad
 I_S^{\rm msg}=I(x_S;\hat v\mid M_{\bar S}).
\]
Replacing an action by its projected estimate can only decrease either information quantity. Conversely the linear embedding of estimates into actions preserves both.

\begin{proposition}\label{prop:info}
At the required error, simultaneously for all $S$,
\begin{equation}\label{eq:information}
       r(S)b-O(1)\le I_S^{\rm obs}\le I_S^{\rm msg}
                     \le \sum_{i\in S}R_i.
\end{equation}
There are prefix policies with finite expected lengths satisfying $I_S^{\rm msg}\le r(S)b+O(1)$ for all $S$.
\end{proposition}
\begin{proof}
Given $x_{\bar S}$, the target has a Gaussian residual of rank $r(S)$ with fixed covariance, because the Gaussian law is nonsingular on $\cX$. In coordinates of that residual the conditional differential entropy is constant. The entropy given also $\hat v$ is at most $-r(S)b+O(1)$ by the Gaussian entropy bound for the error. If the posterior lacks a density with positive probability on these coordinates, the information is infinite. Rank zero is immediate. By \eqref{eq:policy},
\[
 I_S^{\rm msg}= I(x;\hat v\mid M_{\bar S})
       \ge I(x_S;\hat v\mid x_{\bar S},M_{\bar S})
       \ge I_S^{\rm obs}.
\]
Here $\hat v$ is independent of $x_{\bar S}$ given $x_S,M_{\bar S}$, and $M_{\bar S}$ is independent of $x_S$ given $x_{\bar S}$. The upper bound follows from $H(M_S)\le\sum_{i\in S}R_i$ by the prefix property.

For the final assertion, quantize every reading coordinate on a mesh $\epsilon=c2^{-b}$ and send the signed indices by prefix codes, using a fixed bit at an empty sensor. Extend $F$ linearly to $W$, apply it to the quantized readings, and add independent $N(0,\epsilon^2 I_s)$ noise. A sufficiently small constant $c>0$ ensures the error bound. In the $s-r(S)$ directions orthogonal to $F\cX_S$, the true target is a fixed linear function of $x_{\bar S}$. Given $M_{\bar S}$ these coordinates of $\hat v$ have mean squared prediction error $O(\epsilon^2)$, and the other coordinates have bounded second moments. Thus the conditional differential entropy of $\hat v$ is at most $(s-r(S))\log\epsilon+O(1)$. Given all readings it equals $s\log\epsilon+O(1)$. Subtraction proves the assertion.
\end{proof}

In particular $\cR\subseteq\cR_{\rm seq}\subseteq\cC$. We can also compute the best lower bound from nonnegative combinations of these information terms. Write $\cS$ for the seven nonempty subsets of $\all$. For prices $p\in\R^3_+$ let
\[
   \cA(p)=\{\alpha\in\R_+^{\cS}:\ \textstyle\sum_{S\ni i}\alpha_S\le p_i
                                        \text{ for each }i\}.
\]
With either $I_S=I_S^{\rm msg}$ or $I_S=I_S^{\rm obs}$ we have
\begin{equation}\label{eq:dualinfo}
 \sup_{\alpha\in\cA(p)}\ \inf_{\E\|\hat v-v\|^2\le 2^{-2b}}
             \sum_{S\in\cS}\alpha_S I_S
            =b\min_{a\in\cC}p^\top a+O(1).
\end{equation}
The infimum is over policies \eqref{eq:policy} with finite expected lengths and no individual length budgets. Proposition~\ref{prop:info} gives $b\sum_S\alpha_S r(S)+O(1)$ for the inner infimum, uniformly on $\cA(p)$. Linear programming duality gives \eqref{eq:dualinfo}.

The policy class $\Gamma^*$ defined just before \cite[eq.~(9)]{LTK} consists at $T=1$ of all kernels from joint readings to actions. After relabeling so that $0=p_0\le p_1\le p_2\le p_3$, the objective in that equation uses only the nested weights $\alpha_{\{i,\ldots,3\}}=p_i-p_{i-1}$. At unit prices only the full set occurs. Under $J\le J(u_0)+2^{-2b}$ the observation-conditioned infimum over $\Gamma^*$ is again $b\sum_S\alpha_S r(S)+O(1)$ for these weights. The Gaussian residual lower bound applies to every joint kernel. The matching policy in Proposition~\ref{prop:info} sends every quantized reading and adds Gaussian noise at the decoder. We next seek policies that meet prescribed budgets on the individual word lengths.

\subsection{The eight weights}
To see which local readings may share a word, we study differences on the graph of $F$. Represent this graph by independent equations
\begin{equation}\label{eq:AB}
     Ax=Bv,\qquad A=[A_1\ A_2\ A_3]:W\to P,\qquad
                  B:\R^s\to P .
\end{equation}
Thus the rows of $[A\ {-B}]$ form a basis of the annihilator of the graph. The map $B$ is injective by uniqueness of $v$, and $A$ is onto since $F$ is onto and the rows are independent. Let $D:P\to P/\im B$ be the quotient, expressed in any coordinates. In particular
\begin{equation}\label{eq:cuts}
   \ker(DA)=\cX,\quad U_i=\im A_i,\qquad
   r(S)=\dim\left(\im B\cap\sum_{i\in S}U_i\right).
\end{equation}
Indeed the possible $Bv$ produced on $S$ are exactly the vectors in this intersection.

For a nonempty $S\subseteq\all$ a vector in $\bigcap_{i\in S}U_i$ can occur at every sensor in $S$. A second way for the sensors' contributions to depend on each other is for two vectors at sensors 1 and 2 to have their sum at sensor 3. We use weights for both possibilities.

\begin{definition}\label{def:program}
For $S\in\cS$ put
\[
 L_S=\bigcap_{i\in S} U_i,\qquad
 L_*=\{(x,y)\in U_1\times U_2:x+y\in U_3\}.
\]
For each rational subspace $E\le\Q^2$ set
\[
 L_*(E)=\spn_{\R}\{r x+t y:(r,t)\in E,\ (x,y)\in L_*\}.
\]
The region $\cP$ consists of all $a\in\R^3_+$ for which there are nonnegative real $z_S$ $(S\in\cS)$ and $z_*$ satisfying
\begin{align}
 z_*+\sum_{S\ni i}z_S&\ge\dim U_i-a_i
                            &&(i\in\all),\label{eq:demand}\\
 (\dimq E)z_*+\sum_{S\in\cI} z_S
       &\le\dim D\left(L_*(E)+\sum_{S\in\cI}L_S\right)
                            &&(\cI\subseteq\cS,\ E\le\Q^2).\label{eq:rank}
\end{align}
\end{definition}

The empty collection is included. Bases in \eqref{eq:AB} and \eqref{eq:cuts} only change coordinates, leaving all these dimensions invariant. For each $\cI$ and dimension of $E$ one needs just the smallest right side of \eqref{eq:rank}. On lines $\Q(1,t)$ this is the least rank at rational $t$ of a matrix with constant and affine columns, also testing $\Q(0,1)$ separately. A nonzero minor of generic maximal size gives finitely many possible exceptional roots. We test its rational roots and one rational nonroot. A pencil of rank zero needs no exceptions. For algebraic entries we can expand the minor in a rational basis of a number field and take common rational roots of the coefficient polynomials. Thus $\cP$ is a rational polyhedron. Its computation from exact algebraic entries of \eqref{eq:AB} requires no covariance data beyond the support. For general real entries this procedure presumes exact rank and rational-root tests. The accompanying matrix parser accepts rational data. Appendix~\ref{sec:interval} gives an implementation by ten inequalities in $z_*$.

\begin{theorem}\label{th:main}
For three Gaussian vector sensors and one linear target as in Definition~\ref{def:regions},
\begin{equation}\label{eq:theorem}
 \cP\subseteq\cR\subseteq\cR_{\rm seq}\subseteq\cC,\qquad
             \cR_{\rm seq}\cap\cmin=\cP\cap\cmin .
\end{equation}
If $a_i=0$ or $a_i\ge m_i$ for at least one $i$, then $a\in\cR_{\rm seq}$ also implies $a\in\cP$. Every $a\in\cP$ is attainable by deterministic local prefix codes with uniform error $\|\hat v-v\|\le 2^{-b}$ on $\cX$. If \eqref{eq:AB} can be written with real algebraic entries, these codes can satisfy $R_i\le a_i b+O(1)$.
\end{theorem}

Section~\ref{sec:codes} proves the first inclusion. For the converse, Sections~\ref{sec:entropy}--\ref{sec:local} treat minimal points and Section~\ref{sec:prices} treats zero and full budgets. Section~\ref{sec:algebraic} proves the bounded overhead assertion.

To ask about just one combination of lengths, for $p\in\R^3_+$ put
\[
     L_b(p)=\inf_{\E\|\hat v-v\|^2\le2^{-2b}}\sum_i p_i R_i,\qquad
     \cF_p=\operatorname*{arg\,min}_{a\in\cC}p^\top a .
\]
The infimum is over the prefix policies in \eqref{eq:policy}. To identify the face $\cF_p$ one needs exact comparisons of costs at the rational vertices of $\cC$ and zero tests for the prices. Algebraic prices suffice.

\begin{corollary}\label{cor:prices}
The equality $\cR=\cC$ holds if and only if every vertex of $\cC$ belongs to $\cP$. For every $p\in\R^3_+$,
\begin{equation}\label{eq:gap}
       \liminf_{b\to\infty} L_b(p)/b=\min_{a\in\cC}p^\top a
            \quad\Longleftrightarrow\quad \cF_p\cap\cP\ne\varnothing .
\end{equation}
When the intersection is nonempty the limit exists. Otherwise the lower limit strictly exceeds the cut minimum.
\end{corollary}
\begin{proof}
The vertex criterion follows from \eqref{eq:theorem} because $\cC$ is the convex hull of its vertices plus the nonnegative orthant, and $\cP$ is convex and upward closed. A point of $\cF_p\cap\cP$ gives the upper bound in \eqref{eq:gap}, with the lower bound from \eqref{eq:information}. For strictly positive prices, equality in the lower limit gives a bounded sequence of normalized lengths with weighted sums tending to the cut minimum. A limit point belongs to $\cF_p\cap\cR_{\rm seq}$. Since all of $\cF_p$ is minimal, \eqref{eq:theorem} gives the desired membership. When a price vanishes we use Proposition~\ref{prop:free} in Section~\ref{sec:prices}, which computes the optimum to within $O(1)$ even if the cuts fail.
\end{proof}

In particular, an excluded vertex gives a strict gap for some strictly positive prices. One can use the sum of the tight incidence rows there. It is positive in every coordinate and the vertex is its unique minimizer on $\cC$.

%% file: sections/outer.tex
\subsection{Two lower bounds beyond the cuts}\label{sec:outer}
When the cuts fail, a stronger lower bound can still determine the region. One source of extra cost is the need to describe variations on disjoint blocks of sensors separately, even when they change the target in the same direction. Write $\cT_S=F\cX_S$. For a partition $\mathcal B$ of $S$ consider the loss of dimension
\[
       \sum_{B'\in\mathcal B} r(B')-\dim\sum_{B'\in\mathcal B}\cT_{B'} .
\]
Let $\nu(S)$ be its maximum over the partitions of $S$, with $\nu(\varnothing)=0$.

There is another obstruction when two supported changes give equal readings at one sensor and opposite target changes. For $\{i,j,k\}=\all$ put
\begin{equation}\label{eq:crossrank}
 E_k=\{t\in\R^s:\ \exists u,w\in\cX,\ u_j=w_i=0,\ u_k=w_k,\
                        Fu=t,\ Fw=-t\}.
\end{equation}
Set $\rho=\max_k\dim E_k$. Interchanging $i,j$ negates the subspace, leaving it unchanged. All these dimensions are obtainable by linear elimination.

\begin{proposition}
For every policy at precision $b$,\label{prop:outer}
\begin{align}
   \sum_{i\in S} R_i&\ge \big(r(S)+\nu(S)\big)b-O(1)
                         &&(S\subseteq\all),\label{eq:partition}\\
   \sum_{i=1}^3 R_i&\ge \big(s+\min\{2,\rho\}\big)b-O(1).\label{eq:cross}
\end{align}
For almost sure error $\|\hat v-v\|\le2^{-b}$ one may use $\rho$ in place of $\min\{2,\rho\}$ in \eqref{eq:cross}.
\end{proposition}
\begin{proof}
Write $\Omega$ for all private seeds. To prove \eqref{eq:partition} fix a partition $\mathcal B$ of $S$. Condition on the readings outside $S$ and on $\Omega$, denoting these data by $Z$. Subtract the conditional mean from $x$. The residual is a nonsingular Gaussian on $\cX_S$, independent of $Z$. Write it in coordinates $(T,(U_{B'})_{B'\in\mathcal B})$ for a complement and the direct sum of the spaces $\cX_{B'}$. The words on $B'$ are functions of $Z,T,U_{B'}$. Conditional on $Z,T$ and all the other $U$'s, only those words can describe the remaining $r(B')$ target directions. By the Gaussian estimate of Proposition~\ref{prop:info} and the chain rule,
\[
 H(M_S\mid Z,T)\ge\sum_{B'\in\mathcal B}
 H(M_{B'}\mid Z,T,(U_C)_{C\ne B'})\ge b\sum_{B'\in\mathcal B}r(B')-O(1).
\]
Project the residual target modulo $\sum_{B'\in\mathcal B}\cT_{B'}$. This gives a linear function of $T$, so the same Gaussian estimate yields
\[
             I(T;M_S\mid Z)\ge
             \Big(r(S)-\dim\sum_{B'\in\mathcal B}\cT_{B'}\Big)b-O(1).
\]
Adding the bounds proves \eqref{eq:partition}.

For \eqref{eq:cross} we use a crossing of inputs, as in the finite-field argument of \cite[Theorem~4]{Sun}. Choose a subspace of $E_k$ of dimension $l=\min(2,\rho)$ for a maximizing $k$. In the almost sure case take $l=\rho$. The case $l=0$ follows from \eqref{eq:information}. Use orthonormal coordinates $t\in\R^l$, identify $t$ with its image in the subspace, and choose linear lifts $u(t),w(t)$ in \eqref{eq:crossrank}. Then $g=u+w$ takes values in $\ker F$ and is injective. Indeed $u=-w$ would give $u_i=w_j=0$ and $u_k=w_k=0$, hence $t=0$.

Fix the seeds and let $e(x)=\|\hat v(x)-Fx\|$. If $M(x)=M(x+g(t))$, then
\[
                     M(x+u(t))=M(x+w(t)).
\]
At $i,j$ this follows from the original equalities and at $k$ the readings agree. The two targets differ by $2t$, so one of the two errors is at least $\|t\|$.

Choose linear coordinates $(v,Z_0,T_0)$ on $\cX$ in which $g(t)$ adds $t$ to $T_0$ alone, with $v=Fx$. Define
\[
      V(x)=\int_{\|t\|\le\sqrt l}
                  {\bf1}_{\{M(x)=M(x+g(t))\}}\,dt .
\]
At fixed $v,Z_0,\lfloor T_0\rfloor$ and words, any other possible $T_0$ differs by a $t$ counted in $V(x)$. Thus $V(x)$ bounds the volume of this conditional cell at each of its points. For the Gaussian density $f$ on $\cX$ there is a fixed $C$ with
\[
 f(x)2^{-C(1+\|x\|)}\le \min\{f(x+u(t)), f(x+w(t))\}
                       \qquad(\|t\|\le\sqrt l)
\]
by boundedness of the shifts. Integrating the crossing implication and changing variables separately by each translation yields, after averaging over the seeds,
\[
 \E\!\left[2^{-C(1+\|x\|)} V(x)\right]
       \le 2\,\operatorname{vol}(\mathbb B_l)\,\E e(x)^l
       \le 2\,\operatorname{vol}(\mathbb B_l)\,2^{-lb}.
\]
Indeed after translation the possible $t$ lie in a ball of radius $e$ at that input, and $\mathbb B_l$ is the unit ball. The last estimate uses $l\le2$ under the mean square constraint. Jensen's inequality gives $\E\log V(x)\le-lb+O(1)$.

Write $h_{\rm diff}$ for differential entropy. Since $H(\lfloor T_0\rfloor)$ is finite, the conditional support bound gives
\[
 h_{\rm diff}(T_0\mid v,Z_0,M,\Omega)
       \le H(\lfloor T_0\rfloor)+\E\log V(x)\le-lb+O(1).
\]
The error bound gives $h_{\rm diff}(v\mid M,\Omega)\le-sb+O(1)$, and $Z_0$ has bounded differential entropy. The chain rule in these coordinates gives $I(x;M\mid\Omega)\ge(s+l)b-O(1)$, proving \eqref{eq:cross}.
\end{proof}

Let $\cC^+$ be the polyhedron given by the leading coefficients of \eqref{eq:partition} and \eqref{eq:cross} for mean squared error. Thus
\begin{equation}\label{eq:contain}
                 \cP\subseteq\cR\subseteq\cR_{\rm seq}\subseteq\cC^+\subseteq\cC .
\end{equation}
If all vertices of $\cC^+$ belong to $\cP$, then $\cR=\cC^+=\cP$ by convexity of $\cP$ and upward closure. This sufficient condition uses no convexity assumption on $\cR$.

%% file: sections/codes.tex
\section{Local prefix codes from the rank inequalities}\label{sec:codes}

We encode each quantized reading by a translate of a finite set of integer offsets. We first give size and separation conditions on these sets, then construct them using \eqref{eq:rank}. A different choice of offsets will give an attainable budget outside the program.

\subsection{Covering by translates}
Use arbitrary fixed coordinates in $P$ and its quotient. Suppose that, for every sufficiently large integer $N$, there are nonempty sets $\cZ_i\subseteq[-N,N]^{m_i}\cap\Z^{m_i}$. Write $I=\sum_i A_i\cZ_i$. For the desired budget $a$, require
\begin{equation}\label{eq:set}
 |\cZ_i|\ge N^{m_i-a_i-o(1)},\qquad
 w\in I-I,\ \mi{Dw}\le c_0
        \quad\Longrightarrow\quad \mi w\le c_1,
\end{equation}
where $c_0\ge 1+\|DA\|_\infty$ and $c_1$ is fixed. Here and below a matrix maximum norm is the induced norm. The size requirement measures how many local inputs may use the same word.

For sensor $i$ let $x_i^\natural=\lfloor N(x_i-\lfloor x_i\rfloor)\rfloor$. We cover $\{0,\ldots,N-1\}^{m_i}$ by integer translates of $\cZ_i$. A uniform translation in $[-2N,2N]^{m_i}\cap\Z^{m_i}$ covers any given point with probability
\[
                      p_i=|\cZ_i|/(4N+1)^{m_i}.
\]
Thus one can choose a translate covering at least a fraction $p_i$ of the remaining probability mass of $x_i^\natural$. Repeating this choice covers all points of positive mass in finitely many steps. Append translates for any remaining points. If $J_i$ is the number of translates preceding the first hit, then $\Prob(J_i\ge j)\le(1-p_i)^j$ for $j\ge1$ and $\E J_i\le 1/p_i$.

The encoder sends the signed integers $\lfloor x_i\rfloor$, for instance by a sign bit and unary magnitude per coordinate. This costs bounded expected length. For $l_i=\lceil\log(1/p_i)\rceil$, send the quotient of $J_i$ by $2^{l_i}$ in unary with a terminator and its remainder in $l_i$ bits. The result is a nonempty prefix word, with expected length
\begin{equation}\label{eq:covercost}
             R_i\le m_i\log N-\log|\cZ_i|+O(1).
\end{equation}
The lists and widths are fixed before sampling at each precision.

For two supported inputs with the same words, $NA(x-x')=w+Ae$ with $w\in I-I$ and $\mi e\le1$. Since $DA(x-x')=0$, condition \eqref{eq:set} and injectivity of $B$ give $\|v-v'\|\le C'/N$. The decoder can take the target of any one compatible tuple for each word triple with a nonempty cell. There are only countably many triples. Choosing $N$ just above $C'2^b$ gives the asserted uniform accuracy. It also suffices to have \eqref{eq:set} at a sequence of scales with bounded successive ratios.

\subsection{A separated set of generators}
Suppose \eqref{eq:demand}--\eqref{eq:rank} hold. To construct the sets in \eqref{eq:set} we use generators of types $S\in\cS$ and $*$. Several sensors use the same generator with separate local digits. The key is to count the coefficients that enter the sum of their images in $P$.

Fix $0<\epsilon<1$ and a sufficiently large integer $q$. For each $\nu\in\cS\cup\{*\}$ choose
\[
             l_\nu=\left\lfloor(1-\epsilon) z_\nu
                                      \frac{\log N}{\log q}\right\rfloor
\]
independent generators, uniformly on the ball of radius $N/(Cq\log N)$ in $L_\nu$, independently across types. Generator $u_{Sh}\in L_S$ supplies itself to each $i\in S$, and $(x_h,y_h)\in L_*$ supplies $x_h,y_h,x_h+y_h$ to sensors $1,2,3$, respectively. In each type $h$ runs from $1$ to $l_\nu$. Each sensor lifts its vectors to $W_i$ by a fixed linear right inverse of $A_i$ on $U_i$.

Each sensor takes all sums of its lifts with digits $0,\ldots,q-1$ chosen separately at each occurrence. It adds a grid of at least $c N^{m_i-\dim U_i}$ points in $\ker A_i$ of radius $N/4$ and separation greater than two in maximum norm. Rounding to nearest integers gives $\cZ_i$. The box condition holds for a fixed sufficiently large $C$, since the weights are bounded by \eqref{eq:rank}.

Before rounding, a difference of two such sums mapped by $A$ is
\[
 w_0=\sum_{S,h}c_{Sh}u_{Sh}+\sum_{h=1}^{l_*}(r_h x_h+t_h y_h).
\]
Here $c_{Sh}$ sums the digit differences over $i\in S$. For type $*$ the three differences $d_1,d_2,d_3$ at position $h$ give $(r_h,t_h)=(d_1+d_3,d_2+d_3)$. All coefficients are integers of magnitude at most $3q$. We seek generators for which $\mi{Dw_0}$ exceeds a fixed radius for every nonzero coefficient list.

Fix such a list. Let $\cI$ consist of the $S$ with some $c_{Sh}\ne0$, and let $E$ be the rational span of the pairs $(r_h,t_h)$. The right side $r_0$ of \eqref{eq:rank} for $\cI,E$ is positive because every type used has positive weight. Retain one $u_{Sh}$ with nonzero coefficient per $S\in\cI$ and the generators of type $*$ whose coefficient pairs form a chosen basis of $E$. Conditional on the other generators, $Dw_0$ is a translate of a surjective linear image onto the space defining $r_0$. Integration along the fibers bounds the probability of falling in the prescribed ball by
\[
                           C_q(\log N/N)^{r_0}.
\]
For fixed $q$ there are only finitely many retained maps. For each $\cI,E$ the number of lists is at most
\[
           (7q)^{\sum_{S\in\cI} l_S+(\dimq E)l_*}
                       \le N^{(1-\epsilon/2)r_0}
\]
for large enough $q$, by \eqref{eq:rank}. On a line one coordinate distinguishes the possible pairs. Only finitely many $E$ can occur at fixed $q$, so the union bound gives the separation for all large $N$.

For the rounded difference $w$ we have $\mi{D(w-w_0)}\le\|DA\|_\infty$. Choose the radius larger than $c_0+\|DA\|_\infty$. Then $\mi{Dw}\le c_0$ requires a zero list, so $w_0=0$ and $\mi w\le\|A\|_\infty$. Changing one sensor's digits with the others fixed gives a nonzero list. With the digits fixed, the kernel grid points remain distinct after rounding. Consequently
\[
    |\cZ_i|\ \ge\ c N^{m_i-\dim U_i}
                       q^{l_*+\sum_{S\ni i}l_S}.
\]
Taking $\epsilon\downarrow0$ in successive sufficiently large ranges of $N$, increasing $q$ and then the threshold for $N$ each time, proves \eqref{eq:set} by \eqref{eq:demand}. This completes the direct coding part of Theorem~\ref{th:main}. All randomness in this construction is used to select fixed sets.

\subsection{A spectral criterion and a limitation}
For the vector example in the introduction, we apply Theorem~\ref{th:main} by evaluating \eqref{eq:rank} on the pencil $tI-\Gamma$.

\begin{corollary}\label{cor:spectrum}
Let the readings be $X,Y,X+Y$ with $(X,Y)$ nonsingular Gaussian in $\R^{2m}$, and let the target be $X+\Gamma Y$. Suppose $\Gamma$ and $\Gamma-I$ are invertible. With $d=\max_{t\in\Q}\dim\ker(\Gamma-tI)$,
\begin{equation}\label{eq:spectral}
             \cP=\{a\in\cC:a(\all)\ge m+d\}.
\end{equation}
The minimal points of $\cC$ are the permutations of $(u,m-u,m-u)$ for $0\le u\le m/2$. Such a point is attainable exactly for $u\le m-d$. In particular $\cR=\cC$ if and only if $d\le m/2$. Otherwise $\liminf_{b\to\infty}L_b((1,1,1))/b>3m/2$.

If $d\le2$ and a maximizing $t$ belongs to $\{-1,1/2,2\}$, then $\cR=\cR_{\rm seq}=\cP$. With the almost sure constraint $\|\hat v-v\|\le2^{-b}$ in place of the mean squared error constraint, the same equality holds without the restriction $d\le2$.
\end{corollary}
\begin{proof}
Take $Ax=(x_1+x_2-x_3,x_1+\Gamma x_2)$, $Bv=(0,v)$ and $D$ the first projection. Then $r(\{i\})=0$ and $r(S)=m$ for $|S|\ge2$. Order the budgets as $u=a_{(1)}\le a_{(2)}\le a_{(3)}$. If $u\le m/2$, both other budgets are at least $m-u$, and equality in both gives a minimal point. If $u>m/2$, all three budgets can be reduced to $m/2$.

The $U_i$ have pairwise zero intersection, so \eqref{eq:rank} requires $z_S=0$ for $|S|>1$. We have
\[
       L_*=\{((-\Gamma y,-\Gamma y),(y,\Gamma y)):y\in\R^m\}.
\]
The line $\Q(1,t)$ gives rank $\rank(tI-\Gamma)$ and $\Q(0,1)$ gives $m$. The plane and each singleton give the entire projected space. It follows that the program reduces to the existence of $z=z_*$ with
\begin{equation}\label{eq:spectralone}
           0\le z\le m-d,\qquad
             2z+\sum_i(m-a_i-z)_+\le m .
\end{equation}
Indeed the positive parts are the smallest permissible singleton weights.

For $a\in\cC$, expanding the positive parts by maximizing over subsets shows that the second inequality of \eqref{eq:spectralone} is equivalent to
\[
             z\le m/2,\qquad z\le a_i\ (i\in\all),\qquad
             z\ge 2m-a(\all).
\]
The two-element subsets give exactly the pair cuts. These cuts also imply $a(\all)\ge3m/2$ and $a(\all)+a_i\ge2m$. Thus $z=(2m-a(\all))_+$ works precisely when $a(\all)\ge m+d$, proving \eqref{eq:spectral}. Theorem~\ref{th:main} gives the minimal points that are attainable. The sum price exposes the symmetric point alone, so Corollary~\ref{cor:prices} gives the strict gap.

For the last assertion we calculate $\rho$ in \eqref{eq:crossrank}. Write each supported change by its first two components. For each $k$ the following pairs give all possibilities subject to the last column vanishing.
\[
\begin{array}{c|ccc}
 k&u&w&Fu+Fw\\ \hline
 3&(z,0)&(0,z)&(I+\Gamma)z\\
 2&(-z,z)&(0,z)&(2\Gamma-I)z\\
 1&(z,-z)&(z,0)&(2I-\Gamma)z .
\end{array}
\]
In every row the map $z\mapsto Fu$ is injective. Thus $\rho$ is the largest eigenspace dimension at $-1,1/2,2$. When $\rho=d\le2$, \eqref{eq:cross} gives the sum constraint of \eqref{eq:spectral} for every $a\in\cR_{\rm seq}$. Theorem~\ref{th:main} gives uniform achievability throughout $\cP$. Under an almost sure error bound \eqref{eq:cross} uses the full $\rho$, so $\rho=d$ suffices.
\end{proof}

When $\rho=d>2$, the crossing argument in \eqref{eq:cross} gives the lower bound $m+2$ on the sum coefficient under mean squared error. Under the almost sure error constraint it gives $m+d$.

For the two diagonals in the introduction take $\xi=(X,Y)$ as the state in the realization after \eqref{eq:lqg}. Projection $(X,Y,X+Y)\mapsto(X,Y)$ recovers the state linearly, as required by \cite[Condition~1]{LTK}. Both models have $m=3$, with rank zero on singletons and rank three on each pair and the full set. At unit prices the nested weights in \cite[eq.~(9)]{LTK} reduce to $\alpha_{\all}=1$, giving $3b+O(1)$. For either conditioning in \eqref{eq:dualinfo}, weight $1/2$ on each pair matches the symmetric cut budget $(3/2,3/2,3/2)$, giving $9b/2+O(1)$.

For $\Gamma=\diag(2,3,4)$, $d=\rho=1$ and $\cR=\cC$. The symmetric budget passes with $z_*=3/2$ and all $z_S=0$. By Theorem~\ref{th:main} for algebraic data and the pair bounds in \eqref{eq:information}, $L_b((1,1,1))=9b/2+O(1)$.

For $\Gamma=\diag(2,2,3)$, $d=\rho=2$. Now \eqref{eq:spectral} and the lower bound \eqref{eq:cross} give
\[
 \cR=\cR_{\rm seq}=\cP=\{a\in\cC:a(\all)\ge5\}
\]
by Corollary~\ref{cor:spectrum}. The segment from $(0,3,3)$ to $(1,2,2)$ is attainable. Continuing toward the symmetric point gives excluded points as soon as the first coordinate exceeds one. At $(1,2,2)$ take $z_*=z_{\{1\}}=1$ with all other weights zero. Failure of the rank test at the symmetric point gives a strict gap by \eqref{eq:gap}. To compute its size, we combine the code at $(1,2,2)$ from Theorem~\ref{th:main} with the crossing bound $(3+2)b-O(1)$ in \eqref{eq:cross}. Thus $L_b((1,1,1))=5b+O(1)$, exceeding \eqref{eq:dualinfo} by $b/2+O(1)$ even with conditioning on the actual outside words.

For $m=1$, $\Gamma=3$, the program requires $\sum_i a_i\ge2$. At prices $(2,1,1)$ the cut minimum is two, attained by $(0,1,1)\in\cP$. The point $(1/4,3/4,3/4)$ on the same minimizing face is minimal but unattainable by Corollary~\ref{cor:spectrum}. Thus sharpness at a price need not imply attainability throughout its minimizing face.

Away from the minimal points even the sum constraint of the program can fail for actual codes. Still with $m=1$, $\Gamma=3$, the budget
\begin{equation}\label{eq:thirteen}
                   a=(15/32,47/64,47/64),\qquad a(\all)=31/16
\end{equation}
is attainable. Take integers $L>c_0$, $N=L13^n$ and let
\[
 \cZ_i=\left\{L c_i\sum_{j=0}^{n-1}13^j d_j:0\le d_j<k_i,\ d_j\in\Z\right\},
 \quad c=(3,1,2),\quad k=(4,2,2).
\]
For single-digit differences $\alpha,\beta,\gamma$ before multiplication,
\[
  |3\alpha+\beta-2\gamma|\le 12,\qquad
  3\alpha+\beta-2\gamma=0
           \ \Longrightarrow\ \beta=-\gamma,\quad\alpha=\gamma .
\]
Indeed $3$ divides $\beta+\gamma$, of magnitude at most two. For $w\in I-I$ with $\mi{Dw}\le c_0$, the first component vanishes by divisibility by $L$. Reducing modulo 13 and iterating gives $\alpha=\gamma=-\beta$ at each digit. Each digit then contributes $3\alpha+3\beta=0$ before scaling to the second component of $w$. Thus $w=0$ in \eqref{eq:set}, leaving only $Ae$ in $NA(x-x')=w+Ae$.

Since $|\cZ_i|=k_i^n$, taking $n\log 13=b+O(1)$ with a fixed guard in \eqref{eq:covercost} yields $R_i\le(1-\log_{13}k_i)b+O(1)$. The coefficients lie strictly below \eqref{eq:thirteen} since $13^{17}<2^{64}$. Their sum is $3-\log_{13}16<31/16$.

\subsection{A quantitative bound for rational eigenvalues}
A large eigenspace at a rational eigenvalue can increase the required sum even when \eqref{eq:cross} gives no improvement. We give a lower bound in terms of the three pair slacks and the dimension of the eigenspace.

\begin{proposition}\label{prop:quant}
Under the hypotheses of Corollary~\ref{cor:spectrum} let $t$ be a rational eigenvalue with $d_t=\dim\ker(\Gamma-tI)$. Let $-p/q$ be the following negative number in lowest terms, with $p,q>0$.
\[
   t\quad(t<0),\qquad 1-t\quad(t>1),\qquad 1-1/t\quad(0<t<1).
\]
Put $c_n=\min\{2n-1,5\lfloor\log n\rfloor\}$ for positive integers $n$. For a policy at precision $b$ let
\[
 \sigma_i=\Big(\sum_{j\ne i}R_j-mb\Big)_+,\qquad
 \Sigma=\sum_i\sigma_i,\qquad \tau=\min_{i\ne j}(\sigma_i+\sigma_j).
\]
Then
\begin{equation}\label{eq:quant}
 (m+d_t)b-\sum_i R_i
 \le \tau+\min\{(pq-1)\Sigma,(c_p+c_q)\tau\}+O(1).
\end{equation}
\end{proposition}

Appendix~\ref{sec:quant} compares two linear combinations up to a vector whose matrix has kernel $\ker(\Gamma-tI)$. The entropy bound $(m-d_t)b+O(1)$ for that rounded vector accounts for the coefficient $2m-(m-d_t)=m+d_t$ in \eqref{eq:quant}.

For $a\in\cR_{\rm seq}$ put $s_i=(\sum_{j\ne i}a_j-m)_+$, $S_0=\sum_i s_i$ and $t_0=\min_{i\ne j}(s_i+s_j)$. Moving $\sum_i R_i$ to the right of \eqref{eq:quant} gives a nondecreasing function of the lengths up to a uniform additive constant. Dividing by $b$ and using $R_i/b\le a_i+o(1)$ gives
\[
 m+d_t\le a(\all)+t_0+\min\{(pq-1)S_0,(c_p+c_q)t_0\}.
\]
The additive constant contributes $O(1/b)$. The pair cuts allow us to drop the positive parts and expand the minima into linear inequalities.

Fix a minimal $a$ with $m+d_t>a(\all)$. For any policy put $e_b=\max_i(R_i-a_i b)_+$. Two pair cuts are tight at $a$, so $\tau\le4e_b$. Since $\sum_i R_i\le a(\all)b+3e_b$, the second term in the minimum of \eqref{eq:quant} gives
\[
          e_b\ge\frac{m+d_t-a(\all)}{7+4(c_p+c_q)}\,b-O(1).
\]

For the sum alone, write $L_b=L_b((1,1,1))$. By the pair cuts, $\Sigma=2\sum_i R_i-3mb+O(1)$ and $\tau\le 2\Sigma/3$. Thus
\[
 L_b\ge \left(\frac{3m}{2}+
 \frac{(d_t-m/2)_+}{7/3+2\min\{pq-1,2(c_p+c_q)/3\}}\right)b-O(1).
\]
For $m=1$, $\Gamma=3$ we have $(p,q)=(2,1)$. Combining this lower bound with the sum of the three coefficients $1-\log_{13}k_i$ for $k=(4,2,2)$ gives
\[
        \frac{21}{13}b-O(1)\le L_b\le (3-\log_{13}16)b+O(1).
\]
The number $21/13$ also occurs in Sun's finite-field comparison \cite[Remark~5]{Sun}. These bounds leave the exact leading sum for the real example open.

%% file: sections/entropy.tex
\section{Dimension rules for conditional entropy}\label{sec:entropy}

We turn to the converse. For an exact linear encoder the inputs giving a fixed report form a translate of its kernel. For an arbitrary prefix word we will work with the uncertainty in a random input given a list of words. This section proves the dimension rules we need for that uncertainty. We use conditional versions of the triangle and submodularity inequalities for entropy of sums, cf.\ Tao \cite[Theorem~1.10]{Tao} and Madiman and Kontoyiannis \cite[Theorem~3]{MK}. We include the arguments to account for rounding and for the information given with each draw.

\subsection{Entropy at the required resolution}
Along a sequence of integers $b\to\infty$, let $\Lambda$ be a common conditioning variable. A vector $X$ in this section represents a sequence of uniformly bounded random vectors in a fixed real space, each with an auxiliary variable $L_X$, called its label. Both the law and label may vary with $b$. In the application, $\Lambda$ contains a center and the random seeds. The labels describe information about perturbations of that center. All random elements are on standard Borel spaces.

Write $\rnd{X}=\lfloor 2^b X\rfloor$ componentwise and put
\begin{equation}\label{eq:h}
           h(X)=\lim_{b\to\infty} b^{-1}
                         H(\rnd{X}\mid\Lambda,L_X).
\end{equation}
For a joint vector, its projections inherit the same label. Unless specified as projections of one vector, different summands and factors are drawn independently, with their labels, conditional on $\Lambda$. A prime denotes such a fresh copy. Their joint label lists all the labels. In particular $X+X'$ uses two independent draws given $\Lambda$, with both labels in \eqref{eq:h}. All entropy limits below may be taken on a further common subsequence. Only countably many expressions are used, including the rational directions in \eqref{eq:rank}, and the normalized entropies are bounded. Whenever we derive matching upper and lower limits the conclusion holds on the current sequence.

For a fixed linear map $C$, $\rnd{CX}$ and $\lfloor C\rnd X\rfloor$ determine one another up to a bounded number of choices. The same holds for a fixed number of sums and differences. Hence such changes cost $O(1)$ in conditional entropy. We have $h(CX)\le h(X)$ and $h(CX)\le \rank C$ by covering the bounded image. We also use
\begin{equation}\label{eq:fiber}
      h(X)\le h(CX)+\dim\ker C
\end{equation}
by completing independent rows of $C$ to a basis. These facts apply to any additional common conditioning.

For independent draws in this convention let $L=(\Lambda,L_X,L_Y)$. At finite precision,
\[
 H(\rnd{Y+X}\mid L)-H(\rnd Y\mid\Lambda,L_Y)
       = I(X;\rnd{Y+X}\mid L)+O(1).
\]
Indeed, given the exact $X$, translation changes the entropy of $\rnd Y$ by at most one bit per coordinate, and the conditional law of $Y$ depends only on $\Lambda,L_Y$. Dividing the difference by $b$ and taking the limit gives
\[
                  g(X\mid Y):=h(Y+X)-h(Y).
\]
For independent draws $X,Y,Z$ and a fixed linear map $C$ we have
\begin{equation}\label{eq:g}
  0\le g(X\mid Y),\qquad
  g(X\mid Y+Z)\le g(X\mid Y),\qquad
  g(CX\mid CY)\le g(X\mid Y).
\end{equation}
For the second inequality, include $L_Z$ in the conditioning and add the independent $\rnd Z$ to $\rnd{Y+X}$. For the third, apply $C$ to the rounded sum and pass from information about $X$ to information about $CX$. In both cases data processing gives the bound because rounding ambiguities cost $O(1)$ bits before division by $b$.

\begin{definition}\label{def:stable}
Call $X$ \emph{stable under addition}, or stable, if $h(X+X')=h(X)$. Write $X\preceq Y$ if $g(X\mid Y)=0$, and $X\simeq Y$ for mutual containment.
\end{definition}

We record the algebra of these comparisons. They concern laws with the prescribed labels, so replacing a vector by a new independently drawn representative does not change a comparison.

\begin{lemma}\label{lem:sum}
Containment is transitive, is preserved by fixed linear maps and implies $h(X)\le h(Y)$ when $X\preceq Y$. If $X,Y\preceq Z$, then $X+Y\preceq Z$. For $X\preceq Y$ and any independent $Z$,
\begin{equation}\label{eq:diminish}
        h(X+Z)-h(X)\ge h(Y+Z)-h(Y).
\end{equation}
On stable vectors, containment is also reflexive. Sums of stable vectors are stable and are least upper bounds. Fixed linear images are stable, and every nonzero rational multiple of a stable vector is equivalent to it.
\end{lemma}
\begin{proof}
By \eqref{eq:g},
\[
 h(X+Z)\le h(X+Y+Z)\le h(X+Y)-h(Y)+h(Y+Z).
\]
For $X\preceq Y$ this gives $h(X+Z)\le h(Y+Z)$, hence transitivity. For \eqref{eq:diminish} use \eqref{eq:g} to get
\[
 h(Y+Z)-h(Y)\le h(X+Y+Z)-h(X+Y)\le h(X+Z)-h(X),
\]
where the first inequality uses $h(X+Y)=h(Y)$. Monotonicity follows from $h(X)\le h(X+Y)$, and for $X,Y\preceq Z$ we have
\[
       0\le g(X+Y\mid Z)=g(X\mid Z+Y)+g(Y\mid Z)=0 .
\]
All these facts hold without stability. Reflexivity is precisely stability. Each stable summand is contained in the sum by \eqref{eq:g}. Taking $Z$ to be a fresh sum proves stability of a sum of stable vectors and the least upper bound assertion. By \eqref{eq:g} linear images preserve these comparisons. Independent stable draws form a stable joint vector by summing their images under the coordinate injections.

For stable $X$ we also need rational scaling of a single draw. First,
\[
    h(X-X')+h(X'')\le h(X+X'')+h(X'+X'').
\]
The two rounded sums determine the rounded difference up to bounded ambiguity and, given $X,X'$, retain the rounded entropy of $X''$ up to $O(1)$. Hence $h(X-X')=h(X)$ and $-X\simeq X$.

For the induction suppose $(n-1)X\preceq X$, where $n\ge2$. Put
\[
   A_0=X'+(n-1)X-X'',\qquad B_0=X''+X,\qquad
   L=(\Lambda,L_X,L_{X'},L_{X''}).
\]
By addition of contained vectors, $(n-1)X-X''\preceq X$. Thus $\rnd{A_0}$ and $\rnd{B_0}$ each have entropy $b h(X)+o(b)$ given $L$. Given also the exact $X$, the joint entropy is $2b h(X)+o(b)$ since the linear part on $(X',X'')$ is invertible. The rounded values give the rounded sum up to a bounded carry, so
\[
 I(X;\rnd{X'+nX}\mid L)
       \le I(X;\rnd{A_0},\rnd{B_0}\mid L)+O(1)=o(b).
\]
Conditional independence lets us omit $L_{X''}$ on the left. Since $nX$ determines $X$, division by $b$ and passage to the limit give $g(nX\mid X)=0$. Equality $h(nX)=h(X)$ gives the reverse containment. Applying inverse scalings and composing proves the rational assertion.
\end{proof}

We will need to take linear combinations of correlated projections. The following observation also applies when the projected vectors themselves have not been proved stable.

\begin{lemma}\label{lem:dependent}
Let $T=(T_i)_i$ have one label. If $T_i\preceq X_i$ for independent $X_i$, then $T\preceq (X_i)_i$. In particular, for compatible linear maps $C_i$,
\[
          \sum_i C_i T_i\ \preceq\ \sum_i C_i X_i .
\]
Here the left side is evaluated on the single $T$.
\end{lemma}
\begin{proof}
With $T$ independent of the $X_i$ given $\Lambda$, subadditivity gives
\[
         h\big((T_i+X_i)_i\big)\le\sum_i h(T_i+X_i)
                      =\sum_i h(X_i)=h\big((X_i)_i\big).
\]
Use \eqref{eq:g} for the linear combination.
\end{proof}

In particular a discrepancy of normalized entropy zero can be ignored in comparisons. If $T_1,T_2$ have a joint label and $h(T_1-T_2)=0$, then adding either to a fresh $X$ gives the same entropy, by subadditivity in both directions. Indeed $h(T_1+X)\le h(T_2+X)+h(T_1-T_2)$, and conversely. Containment of a fresh $X$ in either $T_i$ also agrees, since $h(T_1)=h(T_2)$.

For a real subspace $L$ choose a fixed basis. Let $\grid(L)$ have independent uniform coordinates on $\{0,2^{-b},\ldots,1-2^{-b}\}$ in this basis, jointly independent of $\Lambda$, with no label. We draw it independently of the other vectors and labels given $\Lambda$. Thus $h(\grid(L))=\dim L$. Adding a fresh copy costs at most one extra bit per coordinate before the basis change, so $\grid(L)$ is stable. If $\pi_L$ is the quotient by $L$, any bounded $X$ satisfies
\begin{equation}\label{eq:full}
        h(\grid(L)+X)=\dim L+h(\pi_L X).
\end{equation}
The upper bound follows from \eqref{eq:fiber}. For the lower bound, use the quotient first and then give $X$ to retain the full entropy along $L$. In particular $X\preceq \grid(L)$ means $h(\pi_L X)=0$, and the choice of basis is immaterial. For a linear map $C$ we have $C\grid(L)\simeq \grid(CL)$ by \eqref{eq:fiber} and the rank bound.

\subsection{Conditioning and intersections}
We will impose a linear constraint by giving a rounded linear image as additional information. This retains the dimension of a fiber without choosing an exceptional conditioning value.

\begin{lemma}\label{lem:meet}
For a stable $X$ and a fixed linear map $C$, denote by $X\mid C$ the same vector with $\rnd{CX}$ appended to the label. Then $X\mid C$ is stable,
\[
        X\mid C\preceq X,\qquad h(X\mid C)=h(X)-h(CX).
\]
For stable $X,Y$ in the same space let $X\wedge Y$ be the first projection of $(X,Y)\mid C$ for $C(x,y)=x-y$. In the order on equivalence classes of stable vectors, this is a greatest lower bound of $X,Y$, and
\begin{equation}\label{eq:valuation}
      h(X\wedge Y)+h(X+Y)=h(X)+h(Y).
\end{equation}
For stable $X,Y,Z$ in the same space with $X\preceq Z$, we have
\begin{equation}\label{eq:modular}
           X+(Y\wedge Z)\simeq (X+Y)\wedge Z .
\end{equation}
\end{lemma}
\begin{proof}
Adding the label gives the entropy identity by the chain rule and bounded rounding ambiguity. For containment, conditioning on the extra label can only decrease the entropy of the sum with a fresh $X'$. To check stability, the two extra labels determine $\rnd{C(X+X')}$ up to bounded error. Hence the entropy of the sum with both extra labels, normalized by $b$, is at most
\[
        h(X+X')-h(C(X+X'))=h(X)-h(CX)
\]
in the limit. Independence given the labels gives the reverse bound.

In the difference construction the two projections agree up to a shift known to the resolution of rounding. They are stable by taking an independent product, appending the rounded difference as just proved, and projecting. They are equivalent, lie below $X,Y$, respectively, and have joint and individual entropy $h(X)+h(Y)-h(X-Y)$. This proves \eqref{eq:valuation} by Lemma~\ref{lem:sum}. If $T\preceq X,Y$ is stable, add the same independent $T$ to both original coordinates. The difference is unchanged, so
\[
 h\big((X\wedge Y)+T\big)
     \le h(X+T)+h(Y+T)-h(X-Y)=h(X\wedge Y).
\]
Thus $T\preceq X\wedge Y$. In \eqref{eq:modular} the left side is contained in the right. Applying \eqref{eq:valuation} to both sides gives equal dimensions since $X\wedge(Y\wedge Z)\simeq X\wedge Y$ and $X+Y+Z\simeq Y+Z$. Containment and equality of dimension imply equivalence by symmetry of the sum.
\end{proof}

One more property will allow us to use a shared scalar at several sensors. A stable uncertainty may project onto one full coordinate while having additional entropy in that projection's fibers. We can reduce the latter entropy by augmenting the label.

\begin{lemma}\label{lem:thin}
If $X$ is stable and a fixed real linear form $\lambda$ satisfies $h(\lambda X)=1$, there is a refinement of its label giving a stable $X^\circ$ with
\[
         X^\circ\preceq X,\qquad h(X^\circ)=h(\lambda X^\circ)=1.
\]
\end{lemma}

The proof in Appendix~\ref{sec:auxiliary} uses a random linear form modulo one on the rounded vector. The additional label is only a device in the converse.

%% file: sections/weights.tex
\section{Recovering eight weights from three uncertainties}\label{sec:weights}

The next proposition separates the geometry of the program from the properties of a code. Suppose the local uncertainties are stable and their sum in $P$ loses no normalized entropy under $D$. A deficit in a local dimension can still be supplied by increasing a singleton weight. For this we must know how much entropy can be gained by adding every subset of full local spaces after projection.

\begin{proposition}\label{prop:weights}
Let $Y_i\preceq \grid(U_i)$ be stable vectors in $P$ and $Y=Y_1+Y_2+Y_3$. Suppose there are $\delta_i\ge0$ with
\begin{align}
 h(Y_i)+\delta_i&\ge\dim U_i-a_i, \qquad h(DY)=h(Y), \label{eq:cert1}\\
 h\left(DY+\grid\left(D\sum_{i\in J}U_i\right)\right)
          &\ge h(Y)+\delta(J) \qquad(J\subseteq\all). \label{eq:cert2}
\end{align}
Then $a\in\cP$ for $a\ge0$.
\end{proposition}

\begin{proof}
We compute the weights before adding the deficits, construct a lower bound for every required rank, and then include the deficits. All identities of stable vectors in the proof are up to $\simeq$.

\para{Step 1. The dimensions}
For distinct $i,j,k$ write
\[
 T=Y_1\wedge Y_2\wedge Y_3,\qquad C_{ij}=Y_i\wedge Y_j,\qquad
 N=C_{12}+C_{13}+C_{23}.
\]
Use $z_{ij}$ for $z_{\{i,j\}}$ and likewise for other sets. Put
\[
           z_{123}=h(T),\quad z_{ij}=h(C_{ij})-h(T),\quad
           n=h(N)=z_{123}+\sum_{i<j}z_{ij}.
\]
The last equality follows from \eqref{eq:valuation}, since $C_{ij}\wedge(C_{ik}+C_{jk})=T$. Indeed $C_{ik}+C_{jk}\preceq Y_k$, and $T$ is contained in each of the three pairwise intersections. Also $N\wedge Y_i=C_{ij}+C_{ik}$ by \eqref{eq:modular}. Set $Y_i^+=Y_i+N=Y_i+C_{jk}$. Since $C_{jk}\preceq Y_j^+$ and $C_{ik}\preceq Y_i$, two applications of \eqref{eq:modular} give
\[
 Y_i^+\wedge Y_j^+
   =C_{jk}+(Y_i\wedge (Y_j+C_{ik}))
   =C_{jk}+C_{ik}+C_{ij}=N .
\]
Let $\beta_i=h(Y_i^+)-n$ and $C_i^+=Y_i^+\wedge(Y_j^++Y_k^+)$. From \eqref{eq:valuation},
\begin{align*}
 z_*&=h(C_i^+)-n=n+\beta_1+\beta_2+\beta_3-h(Y),\\
 z_i&=\beta_i-z_*=h(Y)-h(Y_j+Y_k).
\end{align*}
Here $N\preceq Y_j+Y_k$ and $N\preceq C_i^+$. Thus all weights are nonnegative, $z_*$ is independent of $i$, and
\begin{equation}\label{eq:count}
                h(Y_i)=z_{123}+z_{ij}+z_{ik}+z_i+z_* .
\end{equation}

\para{Step 2. Rational directions}
For a rational pair $(r,t)\ne(0,0)$, start with the three independent $Y_i$ and append the rounded value of $Y_1+Y_2-Y_3$ to their joint label. Denote their projections with this label by $X_1,X_2,X_3$ and form
\[
                           Z_{r,t}=rX_1+tX_2
\]
on this single joint vector. By Lemma~\ref{lem:meet} the joint vector and its images are stable. Moreover
\begin{equation}\label{eq:relation}
   Z_{r,t}\preceq \grid(L_*(\Q(r,t))),\qquad
   Z_{r,t}\preceq Y_j+Y_k\quad(j\ne k).
\end{equation}
For the first containment, the projections of $X_i$ modulo $U_i$ and the residual $X_1+X_2-X_3$ have zero normalized entropy. The map to $rX_1+tX_2$ modulo $L_*(\Q(r,t))$ vanishes on the common kernel of those constraints, hence factors through them. For the second containment we can express the combination using any two of the three coordinates up to a residual of zero normalized entropy. Use Lemma~\ref{lem:dependent}, $X_i\preceq Y_i$ and rational scaling. A residual of zero normalized entropy is contained in zero by definition.

By the construction of the meet, $Z_{1,0}=Y_1\wedge(Y_3-Y_2)=Y_1\wedge(Y_3+Y_2)$, where we used rational scaling. Consequently
\[
                  Z_{1,0}+N=C_1^+,\qquad Z_{0,1}+N=C_2^+
\]
by \eqref{eq:modular}. If $r\ne0$, then $C_1^+\preceq Z_{r,t}+Y_2^+$ by writing $X_1=r^{-1}(Z_{r,t}-tX_2)$ and using Lemma~\ref{lem:dependent}. Since $C_1^+\wedge Y_2^+=N$, we obtain
\[
 h(Z_{r,t}+N)-n\ \ge\
 h(Z_{r,t}+Y_2^+)-h(Y_2^+)\ \ge\ z_*
\]
by \eqref{eq:diminish} and \eqref{eq:valuation}. If $t\ne0$, one can use $C_2^+$ and $Y_1^+$ instead. For the whole plane, $Z_{1,0}+Z_{0,1}$ gains $2z_*$ over $N$, since $C_1^+\wedge C_2^+=N$. These two summands are independent draws under the convention of Section~\ref{sec:entropy}.

\para{Step 3. A witness for each inequality}
Fix $\cI,E$ and write $L=L_*(E)+\sum_{S\in\cI}L_S$. First sum the $C_{ij}$ and $T$ selected by the nonsingletons of $\cI$, taking zero for an empty sum. This vector is contained in $N$ and has entropy at least the sum of the corresponding weights by Step 1. For a line add $Z_{r,t}$ on that line, for the plane add $Z_{1,0}+Z_{0,1}$, and for $E=0$ add nothing. The entropy gain is at least $(\dimq E)z_*$ by Step 2 and \eqref{eq:diminish}.

Finally add $Y_i$ for each $i$ in $J=\{i:\{i\}\in\cI\}$. At each such addition the previous sum lies below $Y_j+Y_k$ for the other two indices, by \eqref{eq:relation} and the definition of the intersections. The gain is therefore at least $z_i$. The resulting sum $Z$ satisfies
\begin{equation}\label{eq:witness}
 Z\preceq Y,\qquad Z\preceq \grid(L),\qquad
 h(Z)\ge\sum_{S\in\cI}z_S+(\dimq E)z_* .
\end{equation}
For the second assertion, containment in both $\grid(U_i)$ and $\grid(U_j)$ implies zero entropy modulo $U_i\cap U_j$, by taking the two quotient maps together. This also applies to $T$.

Since $Z\preceq Y$, the inequality $g(Y\mid Z)\ge g(DY\mid DZ)$ and $h(DY)=h(Y)$ give $h(DZ)=h(Z)$. Put $V=\grid(D\sum_{i\in J}U_i)$. Then $DZ,V\preceq \grid(DL)$, so
\[
          \dim DL\ge h(DZ+V)
              \ge h(Z)+h(DY+V)-h(DY)
              \ge h(Z)+\delta(J)
\]
by \eqref{eq:diminish} and \eqref{eq:cert2}. Thus increasing each $z_i$ by $\delta_i$ preserves every required bound \eqref{eq:rank}. Equations~\eqref{eq:count} and~\eqref{eq:cert1} give \eqref{eq:demand} for these increased weights.
\end{proof}

\para{Subspaces}
For real subspaces $Y_i\subseteq U_i$ the same proof gives
\begin{equation}\label{eq:subspaces}
 D\text{ injective on }\sum_i Y_i
 \quad\Longrightarrow\quad
 \big(\dim U_i-\dim Y_i\big)_{i=1}^3\in\cP .
\end{equation}
Indeed, take $h=\dim$, $\delta_i=0$ and use sums, intersections and inclusions. For \eqref{eq:relation} take the image
\[
 Z_{r,t}=\{rx+ty:x\in Y_1,\ y\in Y_2,\ x+y\in Y_3\}.
\]
The proof of \eqref{eq:witness} now gives a subspace of $L$ on which $D$ is injective.

We also use \eqref{eq:subspaces} over a number field $\K\subset\R$ of degree $d_K$ over $\Q$ when $A,B,D$ are defined over $\K$. For $l$ copies take rational subspaces $Y_i\subseteq U_i(\K)^l$, where $(\K)$ denotes points over $\K$. Apply $D$ componentwise and replace $\dim Y_i$ by $\dimq Y_i/(l d_K)$. Indeed all the subspace calculations hold with this normalized dimension. Each $L$ in \eqref{eq:witness} has a basis over $\K$, so the projected witness lies in $D(L(\K))^l$, of rational dimension $l d_K\dim DL$. Thus the right sides of \eqref{eq:rank} are unchanged.

%% file: sections/vertex.tex
\section{What tight cuts imply about the words}\label{sec:vertex}

Fix $a\in\cR_{\rm seq}\cap\cmin$ and policies satisfying \eqref{eq:rates} along a sequence. We will apply \eqref{eq:subspaces} to images of report kernels in the singleton case and verify the hypotheses of Proposition~\ref{prop:weights} in the other cases. We use only that the tight cuts cover the sensors. At a minimal point between vertices, the tight sums need not determine the individual lengths.

\subsection{Small perturbations of a Gaussian center}
The estimates will be needed on lower-dimensional sets of perturbations. To transfer the original individual length bounds, choose a center $P_0$ with the Gaussian input law conditioned on $\|P_0\|\le b$, independently of the private seeds. Let $\Lambda$ consist of this center and all four seeds. In this section and Section~\ref{sec:local}, $x$ denotes a perturbation in $\cX$ independent of $\Lambda$, and $v=Fx$ its contribution to the target. Denote the words at input $P_0+x$ by
\[
 M(x)=(M_i(x_i))_{i\in\all}.
\]
Thus $M_i(x_i)$ is a deterministic function of $\Lambda$ and $x_i$. Write $\hat v(P_0+x)$ for the decoder output from $M(x)$ using the seed in $\Lambda$. Call a perturbation small when $\|x\|\le C b^{-2}$ for a fixed $C$.

For every small perturbation, the law of $P_0+x$ is dominated by $1+O(1/b)$ times the original law, uniformly for fixed $C$. Indeed in coordinates on $\cX$ the Gaussian log density is a quadratic polynomial. Translating it by $O(b^{-2})$ on a ball of radius $b+2$ changes it by $O(1/b)$, and truncation has exponentially small cost. The argument applies also to radius $b+1$ and to mixtures of such translations. Applying this density bound to the nonnegative losses transfers their expectations. For the estimation error $e=\hat v(P_0+x)-F(P_0+x)$ we obtain $\E\|2^b e\|^2=O(1)$, averaging over the center, perturbation and seeds. For the lengths it gives
\begin{equation}\label{eq:changed}
  \E\ell(M_i(x_i))\le a_i b+O(\Delta_b),\qquad
  \Delta_b=\log(b+2)+\max_i(R_i-a_i b)_+=o(b),
\end{equation}
where $R_i$ refer to the original Gaussian law.

We also need input grids whose exact images under real linear maps have the expected size at resolution $2^{-b}$. This prevents a word from using extra digits of an irrational projection to distinguish too many grid points.

\begin{lemma}\label{lem:grid}
For any finite list of fixed linear maps on finite products of scalar coordinates, there are finite grids $G_b$ in $[-b^{-3},b^{-3}]$, with spacing at least $2^{-b}$ and $|G_b|=2^{b-o(b)}$. For each listed map $C$ of rank $r$ on $d$ coordinates,
\[
          |C G_b^d|\le 2^{rb+o(b)},\qquad
          H(\rnd{C U})=rb+o(b)
\]
when $U$ is uniform on $G_b^d$.
\end{lemma}

Appendix~\ref{sec:auxiliary} gives a proof. We choose the grids for all the maps needed in each argument, including the joint maps used in conditioning. Thus if $C_1,C_2$ and their stack are in the list,
\begin{equation}\label{eq:gridconditional}
 H(\rnd{C_1U}\mid C_2U)
   \ge \big(\rank(C_1,C_2)-\rank C_2\big)b-o(b),
\end{equation}
where $\rank(C_1,C_2)$ denotes the rank of the stack. This follows by subtracting the exact entropy bound for $C_2U$ from the joint rounded entropy.

\subsection{Entropy under supported perturbations}
We first identify the target variations that the tight cuts must supply. Let
\begin{equation}\label{eq:active}
        \cX_0=\sum_{S\ {\rm tight}}\cX_S,\qquad
        V_i=\pr_i\cX_0,\qquad V=\bigoplus_i V_i .
\end{equation}
Tightness determines word entropies on grids in spaces containing $\cX_0$. We then compare words under fixed small shifts in $\cX_0$.

\begin{lemma}\label{lem:saturation}
Fix a subspace $\cX_0\subseteq\cU\subseteq\cX$, a basis of $\cU$ and a linear map $C$ vanishing on $\cX_0$. Use Lemma~\ref{lem:grid} for $F,C$, the coordinate projections and their stacks in this basis. If $x$ has independent uniform grid coordinates on $\cU$, then
\begin{equation}\label{eq:saturated}
       H(M_S(x_S)\mid\Lambda,Cx)=a(S)b+o(b)
                          \qquad(S\subseteq\all).
\end{equation}
Moreover $F\cX_0=\R^s$.
\end{lemma}
\begin{proof}
For a tight $S$, fixing $x_{\bar S},Cx$ leaves the variation space $\cX_S$, since $\cX_S\subseteq\cX_0\subseteq\ker C$. By \eqref{eq:gridconditional}, $\rnd{Fx}$ still has entropy at least $r(S)b-o(b)=a(S)b-o(b)$. From $\Lambda,M(x)$ we can form $\tilde v=\hat v(P_0+x)-FP_0$. The integer difference
\[
       D_b=\rnd{\tilde v}-\rnd{Fx}
       \quad\text{satisfies}\quad \mi{D_b-2^b e}\le1 .
\]
Thus $\E\|D_b\|^2=O(1)$. Adding independent uniform noise on $[0,1)^s$ gives a vector of differential entropy $H(D_b)$, which is $O(1)$ by the Gaussian entropy bound. Since $\Lambda,x_{\bar S}$ determine the complementary words,
\[
 H(M_S(x_S)\mid\Lambda,Cx,x_{\bar S})\ge a(S)b-o(b).
\]
By \eqref{eq:changed}, $H(M_j)\le a_j b+o(b)$ for each $j$. Conditioning further on $x_{\bar S}$ and applying the chain rule, we obtain for $i\in S$
\[
 H(M_i\mid\Lambda,Cx,M_{\all\setminus\{i\}})
   \ge H(M_S\mid\Lambda,Cx,x_{\bar S})-\sum_{j\in S\setminus\{i\}}H(M_j)
   \ge a_i b-o(b).
\]
As the tight sets cover the indices, the chain rule proves \eqref{eq:saturated}.

If $F\cX_0\ne\R^s$, take $\cU=\cX$ and $C=\lambda F$ for a nonzero linear form $\lambda$ vanishing on $F\cX_0$. The rounded $Cx$ has entropy $b-o(b)$ and can be estimated from $M(x),\Lambda$ with bounded rounded error entropy. This contradicts \eqref{eq:saturated} for all words together and their total length bound.
\end{proof}

By \eqref{eq:AB}, $\ker A=\{x\in\cX:Fx=0\}$. At $P_0+z$ and $P_0+z+w$ we compare the words in both directions given the center and seeds. The shift $w$ is prescribed before drawing the center, seeds and kernel perturbation $z$. Uniformity over laws of $z$ will allow further conditioning.

\begin{lemma}\label{lem:shift}
Let $z$ be any small random perturbation in $\ker A$ independent of $\Lambda$. For every fixed small $w\in\cX_0$,
\begin{equation}\label{eq:predict}
     H(M(z+w)\mid\Lambda,M(z))+
     H(M(z)\mid\Lambda,M(z+w))=O(\Delta_b).
\end{equation}
In particular $H(M_i(z_i+u)\mid\Lambda,M(z))=O(\Delta_b)$ for fixed small $u\in V_i$. The constants are uniform for each fixed size bound $C$ in the definition of small perturbations.
\end{lemma}
\begin{proof}
Let $S$ be tight. Take any fixed small $w_0\in\cX$. Let $T$ be uniform on a box of side $b^{-2}$ about zero in basis coordinates of $F\cX_S$, independent of $z,\Lambda$, and let $J$ be a linear right inverse of $F$ there with image in $\cX_S$. For the input $P_0+z+w_0+JT$, the outside words are $M_{\bar S}((z+w_0)_{\bar S})$ and the target is $F(P_0+w_0)+T$. Given $\Lambda$ and those words, the inside words must supply at least
\[
                     a(S)b-2a(S)\log b-O(1)
\]
bits about $T$ by independence and the mean squared error bound. The logarithmic term is the loss of differential entropy from shrinking the box. The word entropy on $S$ is at most $a(S)b+O(\Delta_b)$ by \eqref{eq:changed}. Thus
\[
 H(M_S((z+w_0+JT)_S)\mid\Lambda,M_{\bar S}((z+w_0)_{\bar S}),T)
                         =O(\Delta_b).
\]
Start this estimate with center radius $b+1$. At each fixed value of $T$ translate the center by $JT$. This leaves its outside coordinates unchanged. The translated ball contains the original radius-$b$ ball, and on the latter the ratio of the original center density to the translated one is bounded by the same quadratic density comparison. The entropy integrand at fixed center and seeds is nonnegative. Integration therefore gives, with the original $\Lambda$,
\begin{equation}\label{eq:transfer}
      H(M_S((z+w_0)_S)\mid\Lambda,M_{\bar S}((z+w_0)_{\bar S}))
                         =O(\Delta_b).
\end{equation}

For a further fixed small shift in $\cX_S$ the outside words are unchanged. By \eqref{eq:transfer} before and after that shift, each word tuple has conditional entropy $O(\Delta_b)$ given the other tuple and $\Lambda$. Every $w\in\cX_0$ is a sum of such shifts with norms bounded by a constant times $\|w\|$, by a fixed linear section of the sum map. Taking $w_0$ successively equal to the partial sums and using the chain rule proves \eqref{eq:predict}. A fixed linear lift of $u$ through $\pr_i:\cX_0\to V_i$ proves the last assertion.
\end{proof}

\subsection{Which quotient coordinates are visible?}
To extend the analysis beyond $\cX_0$, consider the maps
\begin{equation}\label{eq:visible}
     Q_i:\cX/\cX_0\longrightarrow W_i/V_i,\qquad
                      x+\cX_0\longmapsto x_i+V_i .
\end{equation}
If $\all$ is tight the quotient is zero. If $\all\setminus\{i\}$ is tight then $Q_i$ is injective. Indeed, when $x_i\in V_i$ we can subtract an element of $\cX_0$ matching this coordinate, and the difference belongs to $\cX_{\all\setminus\{i\}}$. The other two kernels have a common coordinate basis, obtained by extending a basis of their intersection in each kernel and then in the whole quotient. Thus whenever there is a tight cut of size at least two,
\begin{equation}\label{eq:coordinate}
 \cX\cap V=\cX_0,\qquad
 \text{each $\ker Q_i$ is spanned by part of one common basis.}
\end{equation}
Section~\ref{sec:local} will use \eqref{eq:coordinate}. If there is no such cut, every singleton must be tight because the tight sets cover the sensors. We treat that case here, since three kernels need not have a common coordinate basis.

\subsection{Three tight singletons}\label{sec:singletons}
Assume all three singleton bounds are tight. The private subspace $\cX_{\{i\}}$ varies freely at sensor $i$ alone. Choose a local complement of its projection at every sensor. A lift of a vector in the quotient by the three private spaces can be taken in these complements by subtracting its private parts. Split each private space into the kernel of its target map and a complement. In the resulting coordinates the supported inputs and target have the form
\begin{equation}\label{eq:private}
 x_i=(u_i,d_i,Q_i t),\qquad
       v=\sum_i B_i u_i+Jt,\qquad
 u_i\in\R^{a_i},\quad t\in\R^d .
\end{equation}
All $u_i,d_i,t$ vary freely and the $B_i$ are injective by the splitting and tightness. Here $Q_i$ denote the quotient maps for the sum of the private spaces. We show that a code attaining these three budgets requires a linear solution for the contribution of $t$.

\begin{proposition}\label{prop:private}
In \eqref{eq:private}, if $a\in\cR_{\rm seq}$, there are real matrices $G_i$ such that
\begin{equation}\label{eq:factor}
                    J=\sum_i B_i G_i Q_i .
\end{equation}
Consequently $a\in\cP$.
\end{proposition}
\begin{proof}
In coordinates adapted to the three kernels we derive a functional identity on many grid points. Comparing two paths through these points will give linear reports.

\para{Step 1. Bases and maps for the grid}
We need the real version of Brenner's decomposition recalled in \cite[Theorem~1.1]{EW}. We derive it by splitting off lines. If a line belongs to at least two of the spaces $\ker Q_i$, choose a complementary hyperplane containing any kernel that misses the line. One can also split off a line outside the sum of the kernels, or a line in one kernel outside the sum of the other two, taking a complementary hyperplane containing the missed kernels. Each splitting respects all three spaces. On a nonzero remainder they have pairwise trivial intersection and any two sum to the whole remainder. The third is then the graph of an isomorphism between the first two. A basis and its image give two-dimensional blocks with lines generated by $e_1,e_2,e_1+e_2$. Thus on each block, of size $p=1$ or $2$, the three kernels are spanned by sublists of
\[
                    e_1,\ldots,e_p,\quad r=e_1+\cdots+e_p .
\]
Fix this basis. For each direction $h$ listed for a block let $\pi_h$ be the quotient of $\R^d$ by its line. Choose a linear form $\lambda_h$ with $\lambda_h(h)=1$. For $\pi=\pi_r$ choose $p-1$ linear forms on the quotient separating points of the projected block.

Apply Lemma~\ref{lem:grid} once for $B_i,Q_i$, the target in \eqref{eq:private} with $d_i=0$, and the following maps for every block. Include $\pi_h$, the forms $\lambda_h$ on points and differences for edges and junctions, and the $p-1$ forms on $\pi(t-s)$. If $d=0$ there are no blocks and \eqref{eq:factor} is automatic.

\para{Step 2. A common set of values}
Set the private $d_i$ to zero and take the $u_i,t$ with independent uniform coordinates on the resulting grid, adding the center as before. Write $M=M(x)$. Given $\Lambda,t$ the words are independent. Giving also all $u_j$ except $u_i$ leaves $a_i b-o(b)$ bits of rounded uncertainty in $v$. Only $M_i$ can supply those bits. Thus
\[
     H(M_i\mid\Lambda,Q_i t)=H(M_i\mid\Lambda,t)=a_i b+o(b),
          \qquad H(u_i\mid\Lambda,Q_i t,M_i)=o(b).
\]
The last assertion uses determinism and the grid sizes. The total word entropy is at most $a(\all)b+o(b)$, so $H(t\mid\Lambda,M)=db+o(b)$. Also $H(v\mid\Lambda,M)=o(b)$, since the rounded target can be estimated and
$H(v\mid\rnd v)=o(b)$ by Lemma~\ref{lem:grid}.

Order the possible $u_i$ by decreasing conditional mass given $\Lambda,Q_i t,M_i$, breaking ties lexicographically. The index $k_i$ of the realized value satisfies $\E\log k_i=o(b)$, as the mass at position $k$ is at most $1/k$. Comparison with probabilities proportional to $1/k^2$ gives $H(k_i)=o(b)$. Even after revealing the indices and $v$ given $\Lambda,M$, the residual entropy of $t$ is $db+o(b)$. We can therefore fix $\Lambda,M,(k_i)_i,v$ simultaneously so that the conditional support $A_0$ of $t$ has at least $2^{db-o(b)}$ points. On this common set the lists give $u_i=f_i(Q_i t)$ with
\begin{equation}\label{eq:graph}
           Jt+\sum_i B_i f_i(Q_i t)=\text{constant}
                                \qquad(t\in A_0).
\end{equation}

\para{Step 3. Comparing paths}
For each block we seek paths of points in $A_0$ with
\[
       t_j-s_j=\mu_j e_j\quad(1\le j\le p),\qquad
       \pi t_j=\pi s_{j+1}\quad(1\le j<p).
\]
Starting with $s_1$ uniform on $A_0$, we sample $t_j$ uniformly in the fiber through $s_j$ modulo $e_j$, and, for $j<p$, $s_{j+1}$ uniformly in the fiber through $t_j$ modulo $r$. Each point is marginally uniform on $A_0$. Each new point adds at least $b-o(b)$ to the path entropy, since the projection determining the fiber has at most $2^{(d-1)b+o(b)}$ possible values by Lemma~\ref{lem:grid}. Hence the path entropy is at least $(d+2p-1)b-o(b)$.

The projected endpoints $(\pi s_1,\pi t_p)$ have entropy at most $(d+p-2)b+o(b)$. The first projection has rank $d-1$ and their difference belongs to the projected block of dimension $p-1$. Apply the scalar image bounds of Lemma~\ref{lem:grid} to the $p-1$ forms on $\pi(t_p-s_1)$ fixed in Step 1. Given the projected endpoints and $\mu_1$, all $\mu_j$ are fixed since the only relation on the projected $e_j$ is their sum. The remaining data $\lambda_r(s_1)$ and $\lambda_r(s_{j+1}-t_j)$ for $j<p$ specify the whole path at a cost of at most $pb+o(b)$. Hence
\[
 H(\mu_1\mid\pi s_1,\pi t_p)
    \ge \big[(d+2p-1)-(d+p-2)-p\big]b-o(b)=b-o(b).
\]

For large $b$ choose two paths with identical projected endpoints and distinct first edge coefficients. With primes on the second path, $\mu_j-\mu_j'=\lambda$ is the same nonzero number on all edges. Write $g_i(t)=f_i(Q_i t)$ on $A_0$. Define on this block
\[
       T_i e_j=-\frac{g_i(t_j)-g_i(s_j)-g_i(t'_j)+g_i(s'_j)}{\lambda}.
\]
Then \eqref{eq:graph} gives $J e_j=\sum_i B_i T_i e_j$. If $Q_i e_j=0$ then $T_i e_j=0$. If $Q_i r=0$, the increments telescope at the junctions of each path, and the projected endpoints agree across paths. Thus $T_i r=0$. Combining blocks gives $\ker Q_i\subseteq\ker T_i$, so $T_i=G_iQ_i$ and \eqref{eq:factor} follows.

\para{Step 4. Linear reports}
The $a_i$ coordinates of $u_i+G_i Q_i t$ are local linear reports determining $v$. Let $K_i$ be their local kernel. On $Y=\sum_i A_i K_i$ the map $D$ is injective. Indeed $D\sum_i A_i k_i=0$ implies $k\in\cX$ with all reports zero, so $Fk=0$ and $Ak=0$. Since $\dim A_i K_i\ge\dim U_i-a_i$, \eqref{eq:subspaces} and upward closure give $a\in\cP$.
\end{proof}

%% file: sections/local.tex
\section{Local uncertainties and shared coordinates}\label{sec:local}

We now assume \eqref{eq:coordinate}, which covers all remaining minimal points. A coordinate of $\cX/\cX_0$ may be available as a separate reading at some sensors while entering others as a shift in $V_i$. We first work on $\cX_0$ and then lift one quotient coordinate at a time. The lifts have to preserve \eqref{eq:cert2} for every subset simultaneously.

\subsection{Coordinates on the support}
Since $F\cX_0=\R^s$ by Lemma~\ref{lem:saturation}, we can parametrize the support by a linear isomorphism
\begin{equation}\label{eq:lift}
      x=R(v,u)+\sum_{j=1}^{d} w^j t_j,\qquad
      (v,u,t)\in\R^s\times\R^q\times\R^d,\qquad Fx=v .
\end{equation}
Here $R$ maps onto $\cX_0$, $R(0,u)=\Phi u$ parametrizes $\ker A\cap V$, and the $w^j$ lift the common basis in \eqref{eq:coordinate}. We write $\Phi_i=\pr_i\Phi$ and $w_i^j=\pr_iw^j$. We take $Fw^j=0$ by subtracting a vector of $\cX_0$ from each lift. Write
\[
        n_i=\dim V_i,\qquad J_i=\{j:w_i^j\notin V_i\},\qquad
        H_j=\{i:j\notin J_i\}.
\]
Since $Q_i$ in \eqref{eq:visible} is onto and its kernel is a coordinate subspace, the separate quotient readings at $i$ are precisely $(t_j)_{j\in J_i}$ in suitable coordinates. Hence $m_i=n_i+|J_i|$. At a sensor in $H_j$ the shift $w_i^j t_j$ is in $V_i$.

Fix a positive integer $m$ bounding the number of list enlargements in Lemma~\ref{lem:lists}. In \eqref{eq:lift} use Lemma~\ref{lem:grid} for all maps and stacks of Lemma~\ref{lem:saturation} on $\cX_0$ and each $\cX_0+\R w^j$, with $C=0$ or the extra coordinate when present. For each $i$ fix a basis map $B_i^0:\R^{n_i}\to V_i$. Include on the same grid sums of at most $2^{m+1}$ blocks $B_i^0 y$ and at most two further terms chosen from
\[
       \{\pr_i R(v,u),\,\Phi_i u\}
       \ \cup\ \{\Phi_i u+w_i^j t_j:1\le j\le d,\ i\in H_j\}.
\]
Each block and each further term has its own sign and its own scalar inputs. Maps may repeat. These finitely many sums have rank at most $n_i$. Only after obtaining the estimates at fixed $m$ will we let $m$ grow slowly with $b$.

Let $x^0=R(v,u)$ with independent uniform grid coordinates. We also take a $q$-vector $U$ labeled by $M(\Phi U)$ and, for each $j$, a fresh pair $(\widetilde U,T)$ of dimensions $q,1$ labeled by $M(\Phi\widetilde U+w^jT)$. All grid coordinates are independent, uniform and independent of $\Lambda$.

We need the entropy of the unobserved variation in these two types of perturbations. Put
\begin{equation}\label{eq:gamma}
                      \gamma=s+q-a(\all).
\end{equation}
Then, with the indicated labels,
\begin{equation}\label{eq:tags}
                         h(U)=\gamma,\qquad h(T)=1\quad\text{for each }j=1,\ldots,d .
\end{equation}
To see the effect of the labels, let $z=\Phi U$ or $z=\Phi\widetilde U+w^jT$ and put $x=R(v,0)+z$. Thus the full input perturbation is $R(v,U)$ or $R(v,\widetilde U)+w^jT$. Let $C_0$ be constant in either case, or $T$ in the second case. By Lemma~\ref{lem:saturation},
\[
 H(M(x)\mid\Lambda,C_0)=a(\all)b+o(b).
\]
Since $v$ is independent of $\Lambda,C_0$, we have $H(v\mid\Lambda,C_0)=sb+o(b)$ and $H(v\mid\Lambda,C_0,M(x))=O(1)$ by the integer error bound in that proof and the grid spacing. Thus
\[
 H(M(x)\mid\Lambda,C_0,v)=(a(\all)-s)b+o(b).
\]
At each fixed $v,C_0$ the kernel perturbation $z$ remains independent of $\Lambda$. Lemma~\ref{lem:shift} for the shift $R(v,0)$ changes this entropy by $O(\Delta_b)$, giving
\[
 H(M(z)\mid\Lambda,C_0)=(a(\all)-s)b+o(b).
\]
Since $M(\Phi U)$ is determined by $U,\Lambda$, the first label leaves $[q-a(\all)+s]b+o(b)$ bits of entropy in $U$. In the second case the two choices of $C_0$ give $I(T;M(z)\mid\Lambda)=o(b)$. The rounded grid coordinates determine their exact values, proving \eqref{eq:tags}.

\subsection{Lists of translated words}
For $z=\Phi U$ and small fixed $w\in V_i$, Lemma~\ref{lem:shift} gives $H(M_i(z_i+w)\mid\Lambda,M(z))=O(\Delta_b)$. To compare independent local inputs $Z_i$, we need a bound using only a local label and $\Lambda$. We use a list of translates of the local word.

\begin{lemma}\label{lem:lists}
There are independent $Z_i$, also independent of $\Lambda$ and the grid variables already chosen, and deterministic finite lists $\cD_i\subset V_i$ of small shifts containing zero, with labels
\[
            L_i(Z_i)=\big(M_i(Z_i+w): w\in\cD_i\big).
\]
The unlabeled $Z_i$ have finite support in $V_i$ and satisfy $H(\rnd{Z_i})=n_i b+o(b)$. We have $|\cD_i|\Delta_b=o(b)$ and, uniformly for every law of $Y$ supported on $\supp Z_i$ independent of $\Lambda$,
\begin{equation}\label{eq:list}
       H(L_i(Y+w)\mid\Lambda,L_i(Y))=o(b)
                  \qquad(w\in V_i,\ \mi w\le\eta_b).
\end{equation}
Here $\eta_b\downarrow0$ can be taken large enough to bound the norms of all $Z_i$, $x_i^0$, $x_i^0-Z_i$, $\Phi_iU$ and $\Phi_i\widetilde U+w_i^j T$ used below. The exact supports of $x_i^0-Z_i$ and of sums of $Z_i$ with any of these vectors in $V_i$ have size at most $2^{n_i b+o(b)}$.
\end{lemma}
\begin{proof}
For fixed $\epsilon>0$ take $m>2(1+\max_i n_i)/\epsilon$ before choosing the grid. At sensor $i$ start with $Z_i=B_i^0 y$ for $y$ uniform on the product grid and with the list $\{0\}$. Test \eqref{eq:list} with upper bound $\epsilon b$ for all the indicated laws and all shifts of norm at most $1/(m b^2)$. If it fails at $Y,w$, take $Y$ with that law independent of the current input $Z_i$ and all other variables. Replace the input by $Z_i+Y$ and the list by $\cD_i\cup(\cD_i+w)$.

In the first $m$ rounds the inputs are sums of at most $2^m$ original grid points and the offsets have norm at most $b^{-2}$. The chosen maps cover even the sums of two such inputs. Thus the exact supports have the stated size bounds and the input norms are $O_m(b^{-3})$. Translating the center by a fixed vector of norm $o(1)$ changes the average of each conditional list entropy in this argument by $o(b)$. Indeed, at fixed center and seeds the entropy is bounded by the log size of the input support, which is $O(b)$ even for a list. The translated and untranslated center laws differ by $o(1)$ in total variation. This follows from continuity of Gaussian translations in total variation and the vanishing truncation error. Any local shift used for this comparison lifts to $\cX$ with bounded operator norm since $\pr_i\cX=W_i$.

For the enlarged list, the part $L_i(Z_i+Y)$ has entropy given $\Lambda$ at least $H(L_i(Z_i)\mid\Lambda)-o(b)$, by giving $Y$ and translating the center. The part $L_i(Z_i+Y+w)$ given the first part and $\Lambda$ has entropy at least $\epsilon b-o(b)$, by giving $Z_i$ and translating the center using the failed test. Thus each failure increases the entropy by at least $\epsilon b-o(b)$. It cannot exceed $n_i b+o(b)$ by the support bound. The procedure stops before $m$ enlargements. The unlabeled rounded entropy retains the full leading term by conditioning on all the added independent summands.

For fixed $\epsilon,m$ take $b$ large enough that the required norms are at most $1/(m b^2)$ and the support and entropy estimates hold to within $\epsilon b$. Since $\Delta_b=o(b)$ we can also impose $2^m\Delta_b\le\epsilon b$. Taking $\epsilon\downarrow0$ sufficiently slowly gives all assertions with $\eta_b=1/(m b^2)$. The selections at each precision are made before drawing $\Lambda$.
\end{proof}

A single unshifted word can fail \eqref{eq:list}. For instance, let two sensors each observe $(X,Y)$ and the third observe $T_3$, with independent standard Gaussian scalars and target $(X,Y,T_3)$. The first two sensors each compute the parity of $\lfloor 2^{\lfloor b/2\rfloor}X\rfloor$. On even parity they report $X,Y$ respectively and on odd parity they exchange roles. Each sends this bit and its assigned coordinate, and the third sends $T_3$. Self-delimiting signed integer parts and $b+2$ fractional bits give the required error and budget $(1,1,1)$, minimal by the full cut.

Here $V_1=\R^2$. For any local $Z_1$ as in Lemma~\ref{lem:lists}, $\eta_b$ must eventually exceed $2^{-\lfloor b/2\rfloor}$, since a box of that radius meets only $O(2^b)$ rounding cells. The shift $w=(2^{-\lfloor b/2\rfloor},0)$ swaps the chosen coordinate. Given $\Lambda$, $M_1(Z_1)$ has entropy at most $b+O(1)$ by bounded support. Together with $M_1(Z_1+w)$ it determines $\rnd{Z_1}$ up to bounded ambiguity by subtracting the known center and shift. Hence $H(M_1(Z_1+w)\mid\Lambda,M_1(Z_1))\ge b-o(b)$.

\subsection{Adding independent uncertainties}
From now on use the labels of Lemma~\ref{lem:lists} on $Z_i$, and put $Z=(Z_i)_i$. Take limits of their normalized entropies along a common subsequence and write $\gamma_i=h(Z_i)$. We compare $Z_i$ with the local components of $\Phi U$ and, for each $j$, of $\Phi\widetilde U+w^j T$. Their labels are the full tuples $M(\Phi U)$ and $M(\Phi\widetilde U+w^j T)$, respectively.

\begin{lemma}\label{lem:absorb}
The $Z_i$ are stable and
\begin{equation}\label{eq:absorb}
 \begin{aligned}
         \Phi_i U &\preceq Z_i &&(i\in\all),\\
         \Phi_i\widetilde U+w_i^j T &\preceq Z_i
                           &&(1\le j\le d,\ i\in H_j).
 \end{aligned}
\end{equation}
For every $S\subseteq\all$ we have
\begin{equation}\label{eq:noise}
               h(Z_S-x_S^0)\ge\sum_{i\in S}(\gamma_i+a_i),
\end{equation}
with $x^0$ unlabeled. In particular $\delta_i=n_i-\gamma_i-a_i\ge0$.
\end{lemma}
\begin{proof}
We use the following elementary inequality. If $A_0,B_0$ are independent given $\Lambda$ and $L_A,L_B$ are functions of the respective inputs and $\Lambda$, then for a discrete variable $W_0$,
\begin{equation}\label{eq:tensor}
 H(W_0\mid\Lambda,L_A,L_B)
 \le H(W_0\mid\Lambda,L_A,B_0)+H(W_0\mid\Lambda,A_0,L_B).
\end{equation}
Indeed $A_0,B_0$ are conditionally independent given $\Lambda,L_A,L_B$. The mutual information of $W_0$ with one of them can only increase if the other is also given, which yields \eqref{eq:tensor}.

For each $i\in\all$ take $Y=Z_i'$ or $Y=\Phi_i U$, both in $V_i$. For each $j$ and $i\in H_j$ we also take $Y=\Phi_i\widetilde U+w_i^j T$. Write $L_Y$ for the corresponding label. Apply \eqref{eq:tensor} to $L_i(Z_i+Y)$ using $Z_i$ and the input underlying $Y$. Given the latter input, $Y$ is a fixed shift in \eqref{eq:list}. Given $Z_i$, use \eqref{eq:list} for $Z_i'$ and otherwise Lemma~\ref{lem:shift} with each shift $Z_i+w$ for $w\in\cD_i$. These shifts are fixed under this conditioning and the underlying inputs are independent of $\Lambda$. The total cost in the latter case is $O(|\cD_i|\Delta_b)=o(b)$. Thus
\[
          H(L_i(Z_i+Y)\mid\Lambda,L_i(Z_i),L_Y)=o(b).
\]
By conditioning on $Y$ and translating the center as in Lemma~\ref{lem:lists},
\[
          H(L_i(Z_i+Y)\mid\Lambda)
                   \ge H(L_i(Z_i)\mid\Lambda)-o(b).
\]
Since $\Lambda$ and the exact sum determine $L_i(Z_i+Y)$, combining these bounds with the support estimate in Lemma~\ref{lem:lists} gives
\[
 \begin{aligned}
 H(\rnd{Z_i+Y}\mid\Lambda,L_i(Z_i),L_Y)
     &\le H(Z_i+Y\mid\Lambda,L_i(Z_i+Y))+o(b)\\
     &\le n_i b-H(L_i(Z_i)\mid\Lambda)+o(b)\\
     &\le H(\rnd{Z_i}\mid\Lambda,L_i(Z_i))+o(b).
 \end{aligned}
\]
The last inequality uses the full unlabeled rounded entropy of $Z_i$. This proves stability and \eqref{eq:absorb}.

For \eqref{eq:noise} put $\zeta_i=x_i^0-Z_i$. At each fixed $\zeta_i$ the conditional law of $Z_i$ is supported on $\supp Z_i$ and remains independent of $\Lambda$. Apply \eqref{eq:list} with this law and shift $\zeta_i$. Since $0\in\cD_i$, the shifted list contains $M_i(x_i^0)$. Moreover $H(\zeta_i\mid\rnd{\zeta_i})=o(b)$ by the exact support bound of Lemma~\ref{lem:lists} and $H(\rnd{\zeta_i}\mid x_i^0)\ge n_i b-o(b)$. Thus
\[
 \begin{aligned}
 H(M_i(x_i^0)\mid\Lambda,L_i(Z_i),\rnd{\zeta_i})
 &\le H(M_i(x_i^0)\mid\Lambda,L_i(Z_i),\zeta_i)
             +H(\zeta_i\mid\rnd{\zeta_i})\\
 &=o(b).
 \end{aligned}
\]
Write $L=(L_i(Z_i))_i$. Since $M_S(x_S^0)$ is independent of $L$ given $\Lambda$, the chain rule followed by conditioning on the exact $x^0$ gives
\begin{align*}
 H(\rnd{\zeta_S}\mid\Lambda,L)
   &\ge H(M_S(x_S^0)\mid\Lambda)
               +H(\rnd{\zeta_S}\mid\Lambda,L,x^0)-o(b)\\
   &\ge a(S)b+\sum_{i\in S}H(\rnd{Z_i}\mid\Lambda,L_i(Z_i))-o(b)
\end{align*}
by Lemma~\ref{lem:saturation}. This is \eqref{eq:noise}, and its singleton case gives $\gamma_i+a_i\le n_i$.
\end{proof}

We obtain all the necessary lower bounds on $V$ at once. Write $V_J=\bigoplus_{i\in J}V_i$, regarded as a subspace of $W$ with the other coordinates zero, and put $\gamma_{\rm loc}=\sum_i\gamma_i$. For every $J\subseteq\all$,
\begin{equation}\label{eq:activebound}
          h(DA Z+\grid(DA V_J))
                    \ge \gamma_{\rm loc}-\gamma+\delta(J).
\end{equation}
Indeed $DAx^0=0$. In $V$ the vector $Z-x^0+\grid(V_J)$ has entropy at least
\[
               \sum_{i\in\bar J}(\gamma_i+a_i)+\sum_{i\in J}n_i
\]
by \eqref{eq:full} and \eqref{eq:noise}. Applying $DA$ loses at most $s+q$ by \eqref{eq:fiber}, because its kernel in $V$ is $\cX_0$. Now use \eqref{eq:gamma} and $DA\,\grid(V_J)\simeq \grid(DA V_J)$.

\subsection{Lifting one shared coordinate}
A change of $t_j$ in \eqref{eq:lift} can include a change of $u$ without affecting the target. At the sensors in $H_j$ we must arrange that the resulting changes lie below the already chosen $Z_i$ in the order of Definition~\ref{def:stable}. We construct a single joint change for each $j$.

\begin{lemma}\label{lem:lift}
For each $j$ there is a stable labeled vector $(\tau_j,\xi_j)\in\R\times\R^q$ such that
\begin{equation}\label{eq:singlelift}
     h(\tau_j,\xi_j)=h(\tau_j)=1,\qquad
     w_i^j\tau_j+\Phi_i\xi_j\preceq Z_i\qquad(i\in H_j).
\end{equation}
\end{lemma}
\begin{proof}
Write $H=H_j$ and $w=w_H^j$. On $V_H$ let $C$ be the quotient by $\im \Phi_H$ and put $d_0=Cw$. If $d_0=0$, take $\tau_j=\grid(\R)$, and choose $\xi_j$ linear in it so that $\Phi_H\xi_j=-w\tau_j$. This includes $H=\varnothing$.

Suppose $d_0\ne0$. Write $\pi$ for the quotient by its line. By \eqref{eq:absorb} and Lemma~\ref{lem:dependent},
\[
         \Phi_H\widetilde U+wT\preceq Z_H,\qquad d_0T\preceq CZ_H .
\]
Consequently
\begin{equation}\label{eq:unitgain}
        h(CZ_H)=h(CZ_H+d_0T)=h(\pi CZ_H)+1 .
\end{equation}
In fact $T$ has full scalar entropy by \eqref{eq:tags}, so $d_0T\simeq \grid(\R d_0)$ by \eqref{eq:full} and equality of dimensions. We can now condition the stable product $Z_H$ on the rounded image under $\pi C$. Let $X=Z_H\mid(\pi C)$ in the notation of Lemma~\ref{lem:meet}. We have
\[
           h(\pi C X)=0,\qquad h(CX)=h(CZ_H)-h(\pi CZ_H)=1 .
\]
Choose a linear form $\lambda$ with $\lambda d_0=1$. Then $h(\lambda C X)=1$ since the full $C$ image is determined by this scalar and the quotient. Apply Lemma~\ref{lem:thin} to $X$ and $\lambda C$. Put $\tau_j=\lambda C X^\circ$. For a linear map $J_0:V_H\to\R^q$ with $\Phi_HJ_0$ a projection onto $\im \Phi_H$, set
\[
                    \xi_j=J_0(X^\circ-w\tau_j).
\]
The pair is a linear image of a stable vector of entropy one and retains its scalar entropy. The discrepancy $X^\circ-w\tau_j-\Phi_H\xi_j$ has normalized entropy zero. Indeed the defining map $(I-\Phi_HJ_0)(I-w\lambda C)$ vanishes on $\im\Phi_H+\R w=\ker(\pi C)$ and hence factors through $\pi C$. By the common-label comparison following Lemma~\ref{lem:dependent},
\[
 w\tau_j+\Phi_H\xi_j\simeq X^\circ\preceq X\preceq Z_H .
\]
Here the containments follow from Lemmas~\ref{lem:thin} and~\ref{lem:meet}. Projection to each sensor gives \eqref{eq:singlelift}.
\end{proof}

\subsection{All projections after the lifts}
To finish the converse at a minimal point, we compare two experiments. For the lower bound after applying $DA$, we lose at most $s+q$ on $V$ in \eqref{eq:activebound} and exactly $d$ on $W/V$ with independent draws at each visible occurrence. For the upper bound after applying $A$, we use one common draw per coordinate across sensors. Together with $\Phi U$ this gives $d+\gamma$ units of uncertainty in $\ker A$.

\begin{proof}[Proof of the assertion on minimal points in Theorem~\ref{th:main}]
By Proposition~\ref{prop:private} and \eqref{eq:coordinate} we may assume the setting of \eqref{eq:lift}. Given $\Lambda$, take independent local draws
\begin{equation}\label{eq:wide}
   \widehat Z_i=Z_i+\sum_{j\in J_i}
                        (w_i^j\tau_{ij}+\Phi_i\xi_{ij}),
   \qquad \widehat Z=(\widehat Z_i)_i ,
\end{equation}
using fresh copies of \eqref{eq:singlelift} at every occurrence. They are stable. In the quotient by $V_i$ the added coordinates are the distinct $\tau_{ij}$ and have joint entropy $|J_i|$. Given all added vectors the sum retains the entropy of $Z_i$. The matching upper bound follows by subadditivity and \eqref{eq:singlelift}. Thus, writing $m'=\sum_i |J_i|$,
\begin{equation}\label{eq:wideentropy}
     h(\widehat Z_i)=\gamma_i+|J_i|,\qquad
     h(\widehat Z)=\gamma_{\rm loc}+m'.
\end{equation}

\para{Step 1. Lower bounds after projection}
The map induced by $DA$ from $W/V$ to $DAW/DAV$ has kernel $(\cX+V)/V$, of dimension $d$ by \eqref{eq:coordinate}. In \eqref{eq:wide} the independent additions have full entropy $m'$ on $W/V$. Their image modulo $DAV$ has entropy $m'-d$ by \eqref{eq:fiber} and the rank bound. For each $J$, this is also the quotient image of $DA\widehat Z+\grid(DA V_J)$. Given all added pairs, the latter vector is a known translate of $DA Z+\grid(DA V_J)$. Thus the chain rule, independence and \eqref{eq:activebound}, with bounded rounding cost before normalization, give
\begin{equation}\label{eq:after}
  h(DA\widehat Z+\grid(DA V_J))
     \ge m'-d+\gamma_{\rm loc}-\gamma+\delta(J).
\end{equation}

\para{Step 2. A common uncertainty in the kernel}
Given $\Lambda$, take one fresh pair per $j$, independently of $U$ and the draws in \eqref{eq:wide}. With the joint label of $U$ and these pairs, form
\[
               K_0=\Phi U+\sum_{j=1}^d(w^j\tau_j+\Phi\xi_j).
\]
We have $AK_0=0$. In the \emph{input} quotient, \eqref{eq:lift} gives
\[
 K_0+\cX_0=\sum_{j=1}^d(w^j+\cX_0)\tau_j\quad\text{in }\cX/\cX_0 .
\]
Since $\cX\cap V=\cX_0$, these are also the coordinates of $K_0+V$ in $(\cX+V)/V$. The $\tau_j$ have joint entropy $d$ by independence and \eqref{eq:singlelift}. Given all the added pairs, $\Phi U$ retains entropy $\gamma$ by injectivity of $\Phi$ and \eqref{eq:tags}. Subadditivity gives the matching upper bound, so $h(K_0)=d+\gamma$, including $d=0$.

For every $i$, \eqref{eq:absorb} gives $\Phi_i U\preceq Z_i$. The terms with $j\notin J_i$ lie below $Z_i$ by \eqref{eq:singlelift}. For $j\in J_i$ the term has a stable independent copy in \eqref{eq:wide}. By Lemma~\ref{lem:sum}, $(K_0)_i\preceq\widehat Z_i$ for all $i$, and Lemma~\ref{lem:dependent} gives $K_0\preceq\widehat Z$. By applying $A$ to $\widehat Z+K_0$ and then giving $\widehat Z$ we obtain
\[
     \gamma_{\rm loc}+m'=h(\widehat Z+K_0)
                  \ge h(A\widehat Z)+\gamma+d .
\]
For $J=\varnothing$, \eqref{eq:after} gives the reverse bound even after projection. Therefore
\begin{equation}\label{eq:projected}
                h(DA\widehat Z)=h(A\widehat Z)
                      =m'-d+\gamma_{\rm loc}-\gamma .
\end{equation}

\para{Step 3. The program}
Take $Y_i=A_i\widehat Z_i$. These vectors are stable and lie below $\grid(U_i)$. By \eqref{eq:fiber} and \eqref{eq:wideentropy},
\[
     h(Y_i)\ge\gamma_i+|J_i|-(m_i-\dim U_i)
                       =\dim U_i-a_i-\delta_i .
\]
Together with \eqref{eq:projected} this proves \eqref{eq:cert1}. Since $DA V_J\subseteq D\sum_{i\in J} U_i$, \eqref{eq:after} and \eqref{eq:projected} give \eqref{eq:cert2} by monotonicity. Proposition~\ref{prop:weights} proves $a\in\cP$.
\end{proof}

%% file: sections/prices.tex
\section{Zero and full budgets, and zero prices}\label{sec:prices}

The converse for minimal points uses all three sensors. If one sensor has zero leading rate or can afford its full reading dimension, a two-sensor calculation suffices. It also settles prices that leave some lengths uncharged.

\begin{proposition}\label{prop:free}
Every $a\in\cR_{\rm seq}$ with $a_3\in\{0\}\cup[m_3,\infty)$ belongs to $\cP$. For $p\in\R^3_+$ with $p_3=0$,
\begin{equation}\label{eq:zero}
                   L_b(p)=b\min_{a\in\cP}p^\top a+O(1).
\end{equation}
The same assertions hold with the indices permuted.
\end{proposition}
\begin{proof}
For the full budget or a zero price at sensor 3, give the decoder $Z=x_3$ and put $e=0$. For a zero budget at sensor 3, take $Z$ constant and $e=R_3=o(b)$. In this last case $r(\{3\})=0$ by \eqref{eq:information}, so the target is a function of the first two readings. In both cases give all the private seeds, denoted by $\Omega$, to the decoder. Then $H(M_3\mid Z,\Omega)\le e$.

Subtract from $x_1,x_2,v$ their conditional means given $Z$. These means are linear in $Z$. The residual pair has a fixed linear support. Split off its two private spaces as in \eqref{eq:private}. On the quotient each of the two local projections modulo its private space is injective, since a private component can be subtracted. Thus the residual observations have coordinates $(u_1,t),(u_2,t)$ and the residual target is
\[
                B_1u_1+B_2u_2+Jt .
\]
Here $u_1,u_2,t$ are jointly nonsingular Gaussian, independent of $Z$, and we keep all private coordinates. Let $g_i=\rank B_i$ and $g_0=\rank(\pi J)$ for the quotient $\pi$ by $\im B_1+\im B_2$.

For $\{i,j\}=\{1,2\}$, giving $u_j,t,Z,\Omega$ determines $M_j$. Approximating the remaining variation in $B_i u_i$ therefore gives
\[
 H(M_i\mid u_j,t,Z,\Omega)\ge g_i b-e-O(1).
\]
This follows from the Gaussian error bound used in Proposition~\ref{prop:info}, charging at most $e$ for $M_3$. Likewise the target projected by $\pi$ gives
\[
             I(t;M_1,M_2\mid Z,\Omega)\ge g_0 b-e-O(1).
\]
Since $M_1$ is determined by $u_1,t,Z,\Omega$, the chain rule gives
\[
 H(M_1,M_2\mid t,Z,\Omega)\ge
 H(M_1\mid u_2,t,Z,\Omega)+H(M_2\mid u_1,t,Z,\Omega).
\]
Adding the bound on the information about $t$ yields
\begin{equation}\label{eq:two}
          R_i\ge g_i b-e-O(1),\qquad
          R_1+R_2\ge (g_1+g_2+g_0)b-3e-O(1).
\end{equation}

The two endpoints at leading order are
\[
        (g_1+g_0,g_2,c),\qquad (g_1,g_2+g_0,c),
\]
where we take $c=m_3$ for full budget or zero price, and $c=0$ for zero budget. They coincide if $g_0=0$. Using a section of $\pi$ on $\im(\pi J)$, write
\[
                    J=B_1D_1+B_2D_2+D_0T,\qquad \rank T=g_0 .
\]
Sensor $i$ uses $g_i$ linear coordinates for $B_i(u_i+D_i t)$, and we assign the $g_0$ coordinates of $Tt$ to either sensor. These reports on residual observations extend linearly to the original local spaces. Applied to raw inputs they produce the intended values plus linear functions of $Z$. In the full or uncharged case sensor 3 reports $x_3$ so that the decoder can subtract these functions. In the zero-budget case sensor 3 sends a fixed one-bit word. The same convention applies to any sensor with no scalar reports.

Both vectors of report counts belong to $\cP$ by the kernel argument of Proposition~\ref{prop:private}, Step 4. By convexity and upward closure this covers every budget allowed to leading order by \eqref{eq:two} with $a_3\ge c$. For $p_3=0$, choose the cheaper endpoint. For each scalar report send the signed integer part and $b+O(1)$ fractional bits. A fixed guard suffices because reconstruction is linear. The weighted length agrees with the lower bound from \eqref{eq:two} up to $O(1)$. Since every vector of $\cP$ is attainable and that endpoint belongs to $\cP$, this proves \eqref{eq:zero}.
\end{proof}

The leading inequalities in \eqref{eq:two} have the form of Sun's two-user zero-error region over a finite field \cite[Theorem~1]{Sun}. For observation row spaces $\mathcal H_i$ and demand row space $\cD\subseteq\mathcal H_1+\mathcal H_2$, the individual lower bounds there are $\dim\cD-\dim(\cD\cap\mathcal H_j)$ for $j\ne i$. The sum bound adds $\dim(\cD\cap\mathcal H_1\cap\mathcal H_2)$ to their sum. In the residual model, restricting demand rows to $u_i$ has kernel $\cD\cap\mathcal H_j$ and rank $g_i$. On the common coordinates $t$, the rows in the triple intersection form $\{\lambda J:\lambda B_1=\lambda B_2=0\}$, of dimension $\rank(\pi J)=g_0$.\par

%% file: sections/algebraic.tex
\section{Bounded overhead for algebraic data}\label{sec:algebraic}

We have proved the leading-rate assertions in Theorem~\ref{th:main}. For algebraic data we can dispense with the losses in the random construction of Section~\ref{sec:codes}. We first solve an exact linear computation problem. Its copies will correspond to different precisions of the same physical sample.

Assume \eqref{eq:AB} is defined over a number field $\K\subset\R$ of degree $d_K$ over $\Q$. Choose $D$ over $\K$ as well. In an \emph{exact rational-linear code} on $l\ge1$ formal copies, sensor $i$ observes its part of $l$ arbitrary $\K$-valued solutions of \eqref{eq:AB} and reports $s_i$ rational coordinates by a $\Q$-linear map. A $\Q$-linear decoder must give all the target coordinates exactly. The inputs are formal variables with no distribution. Let $\cR_l^{\rm lin}$ consist of the vectors $(s_i/(l d_K))_{i=1}^3$ of all such codes on $l$ copies.

For instance, take the readings $X,Y,X+Y$ and the target $X+\sqrt2\,Y$ over $\Q(\sqrt2)$. Write the readings as $a+b'\sqrt2,c+d\sqrt2,e+f\sqrt2$. On one copy the three rational reports $a,d,e+f$ suffice, since
\[
              X+\sqrt2\,Y=(a+2d)+(e+f-a-d)\sqrt2 .
\]
Each rate is $1/2$. When the three sensors round real readings separately, the third rounded value may differ from the sum of the first two. The construction below recovers this discrepancy at bounded cost.

\begin{theorem}\label{th:field}
The region of exact rational-linear computation satisfies
\[
 \overline{\bigcup_{l\ge1}\big(\cR_l^{\rm lin}+\R_+^3\big)}=\cP .
\]
Every rational $a\in\cP$ dominates a vector in $\cR_l^{\rm lin}$ for some finite $l$. Every real $a\in\cP$ admits deterministic prefix codes on one Gaussian input with uniform error at most $2^{-b}$ and expected lengths at most $a_i b+O(1)$.
\end{theorem}

\subsection{Injectivity on several copies}\label{sec:matrix}
As in Section~\ref{sec:codes}, each generator of type $S$ contributes one aggregate coefficient and each of type $*$ contributes two. We need the map from these rational coefficients to the sum projected by $D$ to be injective. Using several copies lets us choose the generators to achieve this.

Ivanyos, Qiao and Subrahmanyam \cite[Section~5.3]{IQS} discuss block enlargements and deficient image dimensions in noncommutative rank. We prove the rectangular case needed here over $\Q$ with an explicit enlargement bound.

\begin{lemma}\label{lem:matrix}
Let $\cM\subseteq\operatorname{Hom}(\Q^n,\Q^r)$ be a rational matrix space with
\begin{equation}\label{eq:hall}
       \dimq\cM V\ge\dimq V \qquad(V\le\Q^n),
      \qquad \cM V=\spn_{\Q}\{Mv:M\in\cM,\ v\in V\}.
\end{equation}
For each integer $k>n^2$ there is an injective $k$-by-$k$ block matrix whose blocks belong to $\cM$.
\end{lemma}
\begin{proof}
We first pass to the reals, then use induction to handle equality in \eqref{eq:hall}. Under the diagonal action on several copies, \eqref{eq:hall} still holds. Project a subspace onto the first copy and apply the inequality to that projection and inductively to the kernel of the projection. The image of this kernel lies in the kernel of the first projection on the output. Expanding coordinates in a common rational basis of their span therefore proves \eqref{eq:hall} for every finite-dimensional rational subspace of $\R^n$.

To pass to real subspaces we use the following observation. For a finite list $c=(c_1,\ldots,c_h)$ of reals, take monomials of total degree at most $j$ and put
\[
 \cD_j(c)=\spn_\Q\{c^\alpha:\alpha\in\Z_{\ge0}^h,\ |\alpha|\le j\},
 \qquad d_j=\dimq\cD_j(c)\qquad (j\ge0).
\]
These spaces contain $1$ and $c_i\cD_j(c)\subseteq\cD_{j+1}(c)$. Since $1\le d_j\le\binom{j+h}{h}$ and $d_j$ is nondecreasing, some subsequence has $d_{j+1}/d_j\to1$. Otherwise the dimensions would grow at least exponentially.

For a real subspace $V$ choose bases $(v_a)$ of $V$ and $(w_i)$ of $W'=\spn_\R\{Mv:M\in\cM,\ v\in V\}$. Take for $c$ all coordinates of $Mv_a$ in $(w_i)$ for $M$ in a rational basis of $\cM$. Then $V_j=\sum_a\cD_j(c)v_a$ satisfies $\cM V_j\subseteq\sum_i\cD_{j+1}(c)w_i$. The rational inequality gives
\[
      d_j\dim V=\dimq V_j\le\dimq\cM V_j
                   \le d_{j+1}\dim W'.
\]
Dividing by $d_j$ along the subsequence proves $\dim V\le\dim W'$.

We now work in the real span of the matrices, with independent parameters for each block. We prove that some full column minor is a nonzero polynomial, by induction on $n$. The case $n=0$ is immediate. If equality holds on a nonzero proper $V$, the restrictions to $V$ and the induced maps on the quotients by $V,\spn_\R\cM V$ satisfy the same dimension inequality. For the quotients subtract the equality on $V$ from the inequalities on spaces containing $V$. By induction both arrays have nonzero minor polynomials, pulled back to the original parameters. Their product is nonzero, so both arrays can be injective simultaneously. This implies injectivity on the whole space by first passing to the quotient.

Otherwise consider a nonzero input, viewed as an $n$-by-$k$ matrix of rank $t$ with column space $V$. Up to a common scalar it has $t(n+k-t)-1$ parameters. One can retain the rows and columns through an invertible minor of size $t$ and normalize one nonzero entry. Annihilating this input imposes $k\dim\spn_\R\cM V$ independent linear equations on the block parameters, since the rows of blocks vary independently. This is at least $kt$ for $t=n$ and at least $k(t+1)$ for $t<n$. Both bounds exceed the input parameter count.

For each choice of input chart and independent pivots, solving these equations expresses the bad parameters as a subset of the image of a rational map from a space of smaller dimension. Such images have Lebesgue measure zero by covering the domain with countably many compact boxes avoiding the denominators, on each of which the map is Lipschitz. Finitely many charts and pivots suffice. Thus a full minor polynomial is nonzero. Rational parameters can be chosen off its zero set by density.
\end{proof}

\subsection{From weights to an exact linear code}
We prove the formal coding assertions of Theorem~\ref{th:field} in both directions. The rational directions in \eqref{eq:rank} appear here because the two inputs associated with $L_*$ are rational scalars.

Suppose $a\in\cP$ is rational. Choose rational feasible weights, possible by the finite rank description, and an integer $l$ with $n_\nu=l d_K z_\nu$ integral for all eight types. Write $g_S=1$ and $g_*=2$. In Lemma~\ref{lem:matrix} take the domain and codomain
\[
          \bigoplus_\nu(\Q^{g_\nu})^{n_\nu}
                      \longrightarrow (\K^{\rank D})^{l}
\]
in rational coordinates. Each block from one input occurrence to one output copy varies independently. Its possible maps are
\[
 \begin{array}{ll}
     c\mapsto c D u,          &u\in L_S(\K),\\
     (c,e)\mapsto D(c x+e y),&(x,y)\in L_*(\K),
 \end{array}
\]
where $(\K)$ indicates the points over $\K$.

Given a rational domain subspace $V$, let $\cI$ consist of the types $S$ for which $V$ has nonzero projection on at least one occurrence. Let $E$ be the sum of its projections to the occurrences of type $*$. Then
\[
 \dimq V\le \sum_{S\in\cI} n_S+n_*\dimq E,\qquad
 \dimq\cM V=l d_K\dim D\left(\sum_{S\in\cI}L_S+L_*(E)\right).
\]
The second identity holds since each block may act alone, and the indicated image spaces have bases over $\K$. Thus \eqref{eq:rank} implies \eqref{eq:hall}. Multiplying $l$ and all $n_\nu$ by the same factor from Lemma~\ref{lem:matrix} gives one injective choice, with exactly the same allowed block structure.

Use the chosen vectors across the enlarged $l$ copies. For each generator of type $S$ give the same vector to all $i\in S$. For each generator of type $*$ give $x,y,x+y$ to sensors $1,2,3$, respectively. Take local lifts through $A_i$ over $\K$. Sensor $i$ uses as encoding kernel the rational span of its lifts plus the entire local kernel of $A_i$ across the copies.

The lifts at sensor $i$ are independent over $\Q$ modulo that kernel of $A_i$. A nonzero relation at just one sensor would give a nonzero input to the injective projected matrix with zero output. In particular, a coefficient on $x+y$ gives two equal input coefficients. Thus the number of rational coordinates of the local quotient is
\[
       l d_K\dim U_i-\sum_{S\ni i}n_S-n_*\le l d_K a_i
\]
by \eqref{eq:demand}. Each sensor reports these coordinates.

For a supported difference with zero reports, its image under the copies of $A$ is a sum of the chosen generators. For type $S$ we sum the coefficients from $i\in S$. For type $*$ the local coefficients $c_1,c_2,c_3$ give $(c_1+c_3,c_2+c_3)$. The sum projects to zero by \eqref{eq:cuts}, so injectivity gives zero aggregate coefficients. Hence $B\Delta v=0$ in each copy and the targets agree. The induced rational-linear map on the report image extends to a decoder.

Conversely, let $Y_i$ be the image of the local kernel of any exact code under the $l$ copies of $A_i$. The copies of $D$ are injective on $\sum_iY_i$, since a vector there with zero projection arises from a supported difference with zero reports and hence zero targets. Now $\dimq Y_i/(l d_K)\ge\dim U_i-s_i/(l d_K)$. By the rational version of \eqref{eq:subspaces} and upward closure, $\cR_l^{\rm lin}\subseteq\cP$. The latter is a closed rational polyhedron, so density of its rational points and the construction above give the asserted equality.

\subsection{Implementing the code on one sample}
We will identify the discrepancy in each rounded relation from a residue of fixed bit length. To bound the field norm of the difference between two possible discrepancies, we need to control the rounding in every embedding of $\K$. Write $\sigma_1$ for the given embedding. Choose an algebraic integer $\alpha$ with $\K=\Q(\alpha)$ and use the power basis of $\cL=\Z[\alpha]$. Such a generator is obtained by taking a rational linear combination of finitely many generators that separates the $d_K$ embeddings, then multiplying by a common denominator to make it integral. The finitely many forbidden equalities are proper linear conditions on the combination.

Embed $\cL$ using the real embeddings and one from each conjugate pair, writing complex coordinates by real and imaginary parts. This is a lattice since the embedding matrix in the power basis is invertible by the Vandermonde determinant. For an integer $Q\ge2$ rescale the first coordinate by $Q^{d_K-1}$ and every other coordinate by $Q^{-1}$. The covolume is unchanged. Every nonzero vector has length at least one because the product of embedding magnitudes, counting complex coordinates twice, is unchanged. Before scaling it is the absolute determinant of multiplication on $\cL$, a positive integer. The covering radius is bounded uniformly in $Q$. Indeed a lattice Voronoi cell has the fixed covolume and contains the ball of radius $1/2$ about its center. The convex hull of this ball and a point at distance $D_0\ge1$ has volume at least a fixed positive multiple of $D_0$.

\begin{proof}[Completion of Theorem~\ref{th:field}]
We describe a refinement that uses a fixed exact code of $l$ copies, with $s_i$ rational reports from sensor $i$. Suppose the decoder has a target estimate of error at most $1/S$ in maximum norm, where $S\ge1$ is prescribed. We can obtain the initial estimate at $S=1$ from local readings rounded on a fixed fine mesh and sent by signed prefix codes, at bounded expected lengths.

\para{Step 1. Integer coordinates}
Choose a matrix $H$ over $\cL$ with $\ker H=\cX$ and a matrix $J$ over $\cL$ with $Jx=zv$ on $\cX$, for a fixed positive integer $z$. These follow by clearing denominators in $DA$ and a linear extension of the target over $\K$. In the power basis these maps on $\K$-points have integer matrices. Write $H_l,J_l$ for the repeated integer matrices on $l$ copies. Clear denominators separately in each encoding row to obtain a joint integer matrix $E$ whose rows are local. Exactness implies the integer identity
\begin{equation}\label{eq:integer}
                  C\begin{bmatrix}E\\H_l\end{bmatrix}=d_0 J_l
\end{equation}
with an integer matrix $C$ and a positive integer $d_0$. Indeed the kernel of the stack over $\Q$ is contained in the kernel of $J_l$, so rational row operations and clearing denominators suffice.

\para{Step 2. Local words and relation errors}
Independently at each scalar reading $x$, for $j=0,\ldots,l-1$ use the lattice covering bound to choose $w_j(x)\in\cL$ with
\begin{equation}\label{eq:lattice}
 \big|\sigma_1 w_j(x)-Q S Q^{d_Kj}x\big|\le C_0 Q^{1-d_K},
        \qquad |\sigma w_j(x)|\le C_0 Q\quad(\sigma\ne\sigma_1).
\end{equation}
Indeed in the scaled lattice we approximate the point with first coordinate $Q^{d_K}S Q^{d_K j}x$ and all other coordinates zero. A fixed enumeration settles ties measurably. Stack the power-basis coefficients in $w$. Send the local entries of $Ew$ modulo $M=\lceil C_1 Q\rceil$ and of $w$ modulo a fixed positive integer $p$, in fixed-width binary.

The decoder knows $H_l w$ modulo $p$. Since $Hx=0$, \eqref{eq:lattice} gives $\mi{\sigma_1(Hw_j)}=O(Q^{1-d_K})$, while $\mi{\sigma(Hw_j)}=O(Q)$ for every other embedding. These orders hold for differences of two possible values as well. The absolute field norm of each entry of the difference is therefore bounded independently of $Q,S$. A nonzero entry in $p\cL$ would have absolute norm at least $p^{d_K}$. Thus taking $p$ sufficiently large identifies each entry uniquely. There are only finitely many lattice points in the specified box at each $Q$. This determines $H_lw$ exactly and hence $d_0J_lw$ modulo $M$ by \eqref{eq:integer}.

\para{Step 3. Decoding successively}
At layer $j$,
\[
 \sigma_1(d_0Jw_j)=d_0 z Q S Q^{d_K j}v+O(Q^{1-d_K}).
\]
The previous estimate predicts this vector to $O(Q)$, initially by the accuracy $1/S$. The other embeddings are $O(Q)$ and we predict them by zero. The fixed inverse embedding matrix then gives every integer power-basis coefficient to within $O(Q)$. For sufficiently large $C_1$ the residues determine these coefficients exactly. Dividing $\sigma_1(d_0Jw_j)$ by $d_0 z Q S Q^{d_K j}$ gives error at most $C_2/(S Q^{d_K(j+1)})$, as required for the next layer. Here $C_2$ depends only on \eqref{eq:lattice} and the fixed maps, so the same $C_1$ works throughout.

\para{Step 4. Precision and length}
The refinement has expected length $s_i\log Q+O(1)$ at sensor $i$. Only the decoder uses the previous estimate. Each sensor can form its entire word from its own reading since $S,Q$ and the field widths are fixed in advance for the given $b$. The initial signed prefix words followed by the prescribed fixed widths form a prefix code. A sensor with no fields sends one fixed bit. For a rational budget take $l d_K\log Q=b+O(1)$ with enough fixed guard bits to achieve the required Euclidean error.

For general $a\in\cP$ use that $\cP$ is an upward closed rational polyhedron in the nonnegative orthant. It has finitely many rational vertices and every $a$ dominates a convex combination of them. Fix an exact code for each vertex. For a fraction $\theta$ of the combination, refine from $S$ to $S2^{\theta b}$ using that code, choosing $l d_K\log Q=\theta b+O(1)$ with the fixed guard. At the last refinement we include a further fixed guard for the Euclidean norm. There are only finitely many changes of code, so the lengths are at most $a_i b+O(1)$. This proves the remaining assertion of Theorem~\ref{th:main} as well.
\end{proof}

%% file: sections/auxiliary.tex
\section{Two entropy constructions}\label{sec:auxiliary}

The first construction adds a label so that the normalized entropy of the rounded vector given the rounded value of one linear form vanishes. The second gives scalar input grids whose images under finitely many real maps have controlled cardinalities.

\subsection{Retaining one coordinate}
For the proof of Lemma~\ref{lem:thin} the entropy of the vector may vary with the common conditioning variable $\Lambda$. We choose the size of the additional alphabet separately at each value of $\Lambda$.

\begin{proof}[Proof of Lemma~\ref{lem:thin}]
Write $V=\rnd X$, $S=\rnd{\lambda X}$ and $L=L_X$. For a finite random variable $W$ with label $L_W$ write
\[
   \iota_W=-\log\Prob(W\mid \Lambda,L_W),\qquad
   c_W(\ell)=H(W\mid\Lambda=\ell,L_W),
\]
where the first expression uses the mass at the sampled value and the second averages over the label at the indicated $\ell$.

\para{Step 1. Conditional masses}
We claim that $\E|\iota_W-c_W(\Lambda)|=o(b)$ for $W=V,S$ with label $L$. For either variable, use a copy $(W',L')$ independent given $\Lambda$. The integer sum $W+W'$ with labels $L,L'$ has entropy given these labels and $\Lambda$ equal to $H(W\mid\Lambda,L)+o(b)$ by stability, linear mapping and bounded rounding ambiguity. Also
\[
       \E\frac{\Prob(W+W'\mid\Lambda,L,L')}
                    {\Prob(W\mid\Lambda,L)}\le1 .
\]
Indeed, fixing $\Lambda,L,L',W'$ cancels the denominator on summing over $W$. For $D_0=\iota_W-\iota_{W+W'}$ this gives $\E 2^{D_0}\le1$, hence $\E(D_0)_+=O(1)$. The entropy comparison gives $\E D_0=o(b)$. Thus $\E|D_0|=2\E(D_0)_+-\E D_0=o(b)$. Interchanging $W,W'$ and applying conditional Jensen to $|\iota_W-\iota_{W'}|$ proves the claim.

Since $S$ is determined by $V$ up to bounded ambiguity, the conditional information of $V$ given $\Lambda,L,S$ differs in mean absolute value by $o(b)$ from $c_V(\Lambda)-c_S(\Lambda)$. This follows from the identity for the negative logarithms of the conditional masses,
\[
        -\log\Prob(V\mid\Lambda,L,S)
            =\iota_V-\iota_S-\log\Prob(S\mid\Lambda,L,V).
\]
The negative part of $c_V-c_S$ is uniformly bounded by the same ambiguity.

\para{Step 2. A linear form modulo one}
Put $M=2^{\max(0,\lfloor c_V(\Lambda)-c_S(\Lambda)\rfloor)}$. For a vector $\theta$ uniform on the unit cube, consider the integer label
\[
               f_\theta(v)=\big\lfloor M\{\theta^\top v\}\big\rfloor
\]
where braces denote fractional part. For two distinct integer vectors the probability of a common label is at most $2/M$, since their difference gives a uniform scalar modulo one. At a fixed conditioning value of $\Lambda,L,S$, if $V=v$ has conditional mass $p$, the expected mass of its bin over $\theta$ is at most $p+2/M$. Jensen's inequality gives a lower bound $\min(-\log p,\log M)-\log 3$ on the mean negative logarithm of that mass. By Step 1 some deterministic $\theta$ at each precision gives $F_0=f_\theta(V)$ with
\[
      H(F_0\mid\Lambda,L,S)\ge \E\log M-o(b)
                          =\big(h(X)-1\big)b-o(b).
\]
The entropy given only $\Lambda,L$ is at most $\E\log M$. Appending $F_0$ to $L$ therefore gives $h(X^\circ)=h(\lambda X^\circ)=1$ by the chain rule. Conditioning shows $X^\circ\preceq X$.

\para{Step 3. Stability}
The two labels $F_0,F_0'$ determine $f_\theta(V+V')$ up to one carry. Given $\Lambda,L,L'$, this last bin has entropy at least $H(F_0\mid\Lambda,L)-O(1)$, by giving $V'$ and translating the bins on the circle. Thus conditioning on both extra labels reduces the entropy of $V+V'$ by at least $(h(X)-1)b-o(b)$. Since $X$ was stable, the resulting normalized entropy is at most one. The opposite bound follows by giving one summand. This proves stability.
\end{proof}

\subsection{Grids for real linear maps}
For a grid with small exact images, we use the degree spaces $\cD_k(c)$ in the proof of Lemma~\ref{lem:matrix}, Section~\ref{sec:matrix}. Here $c$ lists the coefficients of all the maps in Lemma~\ref{lem:grid}.

\begin{proof}[Proof of Lemma~\ref{lem:grid}]
Choose $k$ with $d_{k+1}/d_k$ close to one and rational bases $m,m'$ of $\cD_k(c),\cD_{k+1}(c)$, of lengths $s=d_k,s'=d_{k+1}$. For a large fixed integer $q$ form the alphabet
\[
           A_0=\left\{\sum_{j=1}^s t_j m_j:0\le t_j<q,\quad
                                  t_j\in\Z\right\}.
\]
There are $q^s$ distinct values. For any listed scalar output on inputs in $A_0$, the coefficients in $m'$ have fixed denominators and magnitude $O_k(q)$. Thus there are at most $(C_k q)^{s'}$ outputs.

Set $l=\lfloor b/(s\log q)\rfloor$. Send a word $w\in A_0^l$ to the real number $\sum_{j=1}^l\omega_j w_j$ with independent $\omega_j$ uniform in $[0,c_0/(b^3 l)]$, with $c_0>0$ fixed small enough that all these real images lie in $[-b^{-3},b^{-3}]$. For two distinct words the probability of distance less than $2^{-b}$ is at most $C_{k,q,c_0}b^3 l2^{-b}$ by conditioning on all but one differing position. As $|A_0|^l\le 2^b$, there are choices for which the graph joining these close pairs has average degree at most $C_{k,q,c_0}b^3 l$. In a random ordering keep vertices that precede every neighbor. They form an independent set and each vertex of degree $d$ is kept with probability $1/(1+d)$. By convexity some such set has at least $|A_0|^l/(1+C_{k,q,c_0}b^3 l)$ members.

Take their real images as the grid. A scalar output has at most $(C_k q)^{ls'}$ values by applying the first count at each position. Choose $s'/s$ near one, then $q$ large and finally $b$ sufficiently large. A diagonal choice gives a scalar upper bound $2^{b+o(b)}$ and grid size $2^{b-o(b)}$. For rank $r$ use $r$ independent output rows. For the entropy lower bound condition on all inputs except those on $r$ independent columns. The remaining map is injective with a fixed inverse on its image. The spacing therefore allows only boundedly many possibilities per rounded output.
\end{proof}

%% file: sections/interval.tex
\section{Computing the weights by an interval test}\label{sec:interval}

The rank computation following Definition~\ref{def:program} can be restricted to a short list of collections. For $j=0,1,2$ let $r_j(\cI)$ be the minimum right side of \eqref{eq:rank} over $\dimq E=j$. Put
\[
    f_u(\cI)=\min_{j=0,1,2}\big(r_j(\cI)-ju\big),\qquad
    \cI_{p,m}=\{S\in\cS:p(S)\ge m\}.
\]
Let $\Pi$ consist of the ten distinct permutations of $(1,0,0),(1,1,0),(2,1,1),(1,1,1)$.

\begin{proposition}\label{prop:interval}
A vector $a\ge0$ belongs to $\cP$ if and only if there is a common
\[
           0\le u\le\min\{r_1(\varnothing),r_2(\varnothing)/2\}
\]
satisfying the ten inequalities
\begin{equation}\label{eq:price}
     \sum_i p_i(\dim U_i-a_i-u)
           \le\sum_{m=1}^{p(\all)} f_u(\cI_{p,m})
                                  \qquad(p\in\Pi).
\end{equation}
Each inequality gives an interval, possibly empty.
\end{proposition}
\begin{proof}
Fix $z_*=u\ge0$. The initial interval is exactly the condition $f_u(\varnothing)=0$. On it $f_u$ is nondecreasing and submodular. Indeed the right side of \eqref{eq:rank} minus $u\dimq E$ is jointly submodular on collections and rational subspaces. For unions and sums the projected spaces add. For intersections the resulting space is contained in the intersection of the projected spaces. Subtracting the modular dimension term preserves the inequality. Taking minimizers at two collections and testing their sum and intersection proves submodularity of $f_u$.

Before imposing \eqref{eq:demand}, the seven remaining weights range over
\[
 \cZ(u)=\left\{z\in\R_+^{\cS}:\sum_{S\in\cI}z_S\le f_u(\cI)
                                   \ \text{for all }\cI\subseteq\cS\right\}.
\]
Put $v(z)=(\sum_{S\ni i}z_S)_{i=1}^3$ and $d_i=\dim U_i-a_i-u$. The compact convex set $v(\cZ(u))$ meets $d+\R_+^3$ exactly when $p^\top d\le\max_{z\in\cZ(u)}p^\top v(z)$ for every $p\ge0$. Indeed any strictly separating functional bounded below on the orthant translate must have nonnegative coefficients.

Order $S_1,\ldots,S_7$ by nonincreasing $p(S)$, breaking ties arbitrarily. Let $\cI_0=\varnothing$ and $\cI_j=\{S_1,\ldots,S_j\}$. Define
\begin{equation}\label{eq:greedy}
 z^p_{S_j}=f_u(\cI_j)-f_u(\cI_{j-1})\qquad(1\le j\le7).
\end{equation}
By submodularity, adjoining $S_j\in\cI$ to $\cI_{j-1}$ increases $f_u$ by at most the gain from adjoining $S_j$ to $\cI\cap\cI_{j-1}$. Summing over $S_j\in\cI$ shows that $z^p\in\cZ(u)$. Every prefix sum of $z^p$ is maximal. By summation by parts $z^p$ therefore maximizes $\sum_j p(S_j)z_{S_j}=p^\top v(z)$. For integer prices summing these saturated prefixes over the levels $1,\ldots,p(\all)$ gives the right side of \eqref{eq:price}. The maximum is linear on each cone of fixed order.

After sorting $p_1\ge p_2\ge p_3$, the only remaining comparison is $p_1$ against $p_2+p_3$. The cone with $p_1\ge p_2+p_3$ is generated by $(1,0,0),(1,1,0),(2,1,1)$, and the other by $(1,1,0),(2,1,1),(1,1,1)$. This gives the ten required prices. Finally $f_u$ is a minimum of affine functions of $u$, proving the interval assertion.
\end{proof}

To recover the weights for a feasible $u$, take the twelve permutations of $(6,3,2)$ and $(4,3,2)$ as representative prices $p$. Each realizes one strict order, and the closures of their order cones cover all nonnegative prices. Thus the convex hull of the twelve $v(z^p)$ from \eqref{eq:greedy} has the same support function in nonnegative directions as $v(\cZ(u))$. By the same separation argument we can choose
\[
 \theta_p\ge0,\qquad \sum_p\theta_p=1,\qquad
 \sum_p\theta_p v(z^p)\ge d .
\]
Using these same coefficients, set $z_S=\sum_p\theta_p z^p_S$ for every $S$ and keep $z_*=u$. Convexity gives \eqref{eq:rank}, and linearity of $v$ gives \eqref{eq:demand}. A vertex of the mixing polytope has at most four positive coefficients by the normalization and three demands.

The supplement \texttt{three-gaussian-sensors.zip} implements the test in exact rational arithmetic. For \texttt{examples/diagonal234.json}, the program \texttt{code/criterion.py} gives the interval $[3/2,3/2]$ for $u$ at $a=(3/2,3/2,3/2)$.

For the price test \eqref{eq:gap} one may compute $\min_{a\in\cP}p^\top a$ directly. For each $i$ take $\cI=\{S:i\in S\}$ and the line of $(1,0),(0,1)$ or $(1,1)$ for $i=1,2,3$, respectively. Then \eqref{eq:rank} gives $u+\sum_{S\ni i} z_S\le\dim D U_i\le\dim U_i$. Thus for fixed $p,u$ the minimum weighted cost is
\[
   \sum_i p_i(\dim U_i-u)-
      \sum_{j=1}^7 p(S_j)\big(f_u(\cI_j)-f_u(\cI_{j-1})\big),
\]
using the order in \eqref{eq:greedy}. This piecewise affine function of $u$ attains its minimum at an endpoint of the initial interval or at a pairwise intersection there of the three affine functions defining some $f_u(\cI_j)$. Comparing with the minimum on the cut vertices tests \eqref{eq:gap}. If the minima differ for strictly positive $p$, Corollary~\ref{cor:prices} and achievability in Theorem~\ref{th:main} give
\[
 \min_{a\in\cC}p^\top a
 < \liminf_{b\to\infty}\frac{L_b(p)}b
 \le \limsup_{b\to\infty}\frac{L_b(p)}b
 \le \min_{a\in\cP}p^\top a .
\]

%% file: sections/quant.tex
\section{The cost of a rational change of coefficient}\label{sec:quant}

We adapt Sun's addition and reflection estimates \cite[Appendix~A.2, Lemma~1, (23), and Appendix~A.4]{Sun} to Gaussian readings at finite precision. Logarithmic dependence on integer coefficients already occurs in the bound of Wu, Shamai and Verd\'u \cite[Theorem~14]{WSV}, also stated in \cite[p.~2]{MW}. For independent integer-valued $Z_1,Z_2$ of finite entropy and positive integers $p,q$, their bound gives
\[
\begin{aligned}
 &H(pZ_1-qZ_2)-H(Z_1+Z_2)\\
 &\quad\le(7\lfloor\log p\rfloor+7\lfloor\log q\rfloor+2)
          \big(2H(Z_1+Z_2)-H(Z_1)-H(Z_2)\big).
\end{aligned}
\]
In \eqref{eq:quant} we account for the rank of a matrix remainder and bound the cost of reflection by $\tau+O(1)$. For the positive coefficients we take the smaller of a bound in the total slack $\Sigma$ and a logarithmic bound in $\tau$.

\begin{proof}[Proof of Proposition~\ref{prop:quant}]
We first bound the uncertainty left by two words. We then use the rank of a remainder matrix to reduce the entropy comparison to integer coefficients, which we handle by successive addition and by binary expansion.

\para{Step 1. A pair of readings}
Write $O_1=X,O_2=Y,O_3=X+Y$ and $B_0=mb$. For any pair $O_i,O_j$ represent its law as a Gaussian pair of means plus two independent $N(0,\epsilon I_m)$ residuals independent of the means. The same $\epsilon>0$ works for all pairs by nonsingularity. Generate the third reading from this pair, and generate the words by \eqref{eq:policy}. Condition on the two means and the two words $M_i,M_j$. Given these data the two readings are independent. Each conditional law depends only on its own mean and word. In particular the marginal law of that mean and word is the same for either choice of partner.

Write $H_b$ for entropy after rounding by $[\cdot]_b$ with this conditioning. Primes in this proof denote independent copies \emph{given the two means and words}. All entropy comparisons allow additive $O(1)$ terms uniform over policies and precisions. For every fixed invertible real linear map $G$,
\[
                         H_b(GZ)=H_b(Z)+O(1).
\]
Indeed $\rnd Z$ determines $\rnd{GZ}$ up to a bounded number of choices, since $G$ maps the unit cube to a bounded set. Applying the same argument to $G^{-1}$ gives the reverse bound. For conditionally independent $A_0,B_1,C_0$ we use
\begin{align}
 H_b(A_0-C_0)+H_b(B_1)&\le H_b(A_0-B_1)+H_b(B_1-C_0),\label{eq:triangle}\\
 H_b(A_0+B_1+C_0)+H_b(B_1)&\le H_b(A_0+B_1)+H_b(B_1+C_0).\label{eq:submod}
\end{align}
In \eqref{eq:triangle} the two differences give the total difference and retain the entropy of $B_1$ given $A_0,C_0$. Inequality~\eqref{eq:submod} follows by the same data processing as \eqref{eq:g}. All rounded entropies here are finite by Gaussian marginal second moments.

For each member $i$ of the pair put $h_i=H_b(O_i)$ and $g_i=H_b(O_i-O_i')-h_i$. These values are independent of the partner. For the remaining sensor $k$, $H_b(O_k)$ still conditions on the means and words of $i,j$ alone. Uniformly over policies and precisions,
\begin{equation}\label{eq:pair}
\begin{aligned}
 h_i&\ge B_0-R_i-O(1),&
 H_b(v)&\le R_k+O(1),\\
 H_b(O_k)&\ge 2B_0-R_i-R_j-O(1),&
 g_i&\le\sigma_i+\min(\sigma_j,\sigma_k)+O(1).
\end{aligned}
\end{equation}
The bound on $h_i$ follows from the fixed residual covariance and $H(M_i)\le R_i$. For $H_b(v)$, we may reveal the independent decoder seed at no information cost. Given also $M_k$, we know $\hat v$. The integer error $D_b=\rnd v-\rnd{\hat v}$ has bounded second moment by the mean squared error constraint, hence bounded entropy as in the proof of Lemma~\ref{lem:saturation}. Thus $H_b(v)\le H(M_k)+H(D_b)\le R_k+O(1)$.

To bound $H_b(O_k)$, observe that the conditional differential entropy of the pair after the two words is at least $-R_i-R_j-O(1)$. The change of variables to $(O_k,v)$ is invertible and real linear. Given also $O_k$, one can simulate its word and the decoder. This bounds the remaining differential entropy of $v$ by $-B_0+O(1)$. Passing from differential entropy of $O_k$ to rounded entropy adds at least $B_0$ by the volume of a rounding cell. Finally $v$ is a sum of invertible linear images of the two readings. Using the negative of the other summand as the intermediate vector in \eqref{eq:triangle} gives
\[
                     h_i+g_i+h_j\le 2R_k+O(1).
\]
This bounds $g_i$ by $\sigma_i+\sigma_j+O(1)$. Changing partners proves \eqref{eq:pair}.

\para{Step 2. The rank of the remainder}
Choose the following signed pair $(U,Y_0)$ of readings $i,j$, so $U+Y_0$ is the remaining reading. In each row $v$ is an invertible linear image of $U+\Theta Y_0$.
\[
\begin{array}{c|ccc}
     &U&Y_0&\Theta\\ \hline
 t<0   &X&Y&\Gamma\\
 t>1   &X+Y&-Y&I-\Gamma\\
 0<t<1 &X+Y&-X&I-\Gamma^{-1}
\end{array}
\]
Let $V=\Theta Y_0$ and $E(a,c)=H_b(aU+cV)$. Then
\[
      pO_k=pU-qV+(pI+q\Theta)Y_0,\qquad
      pI+q\Theta=
      \begin{cases}
         q(\Gamma-tI) & t<0,\\
        -q(\Gamma-tI) & t>1,\\
         (p+q)\Gamma^{-1}(\Gamma-tI) & 0<t<1 .
      \end{cases}
\]
In all three cases the matrix has kernel $\ker(\Gamma-tI)$ and rank $m-d_t$. The vector $(pI+q\Theta)Y_0$ has rounded entropy at most $(m-d_t)b+O(1)$ even without conditioning, by its Gaussian law. Thus \eqref{eq:pair} gives
\begin{equation}\label{eq:remainder}
       (m+d_t)b-\sum_i R_i\le E(p,-q)-E(1,1).
\end{equation}
The cost of changing the sign satisfies
\begin{equation}\label{eq:sign}
               E(p,-q)-E(p,q)\le\min(g_i,g_j)\le\tau .
\end{equation}
Indeed adding the independent $qV'$ cannot decrease the entropy of $pU-qV$. Applying \eqref{eq:submod} with middle summand $qV'$ gives $E(p,-q)\le E(p,q)+g_j$. Interchanging $pU,qV$ and reversing the sign of the difference gives the bound with $g_i$. Now use \eqref{eq:pair}.

\para{Step 3. Positive coefficients}
For positive integers $a,c$ we have
\begin{equation}\label{eq:increment}
          E(a+1,c)-E(a,c)\le g_j+E(1,c)-h_j .
\end{equation}
Indeed the vectors $aU+cV-cV'$ and $U+cV'$ give the new sum and retain $h_j$ given $U,V$. The first entropy is at most $E(a,c)+g_j$ by \eqref{eq:submod}. This proof of \eqref{eq:increment} only uses conditional independence of $U,V$, with $h_j=H_b(V)$ and $g_j=H_b(V-V')-h_j$. For the chosen readings, \eqref{eq:pair} gives
\[
                  E(1,1)+g_j-h_j\le\Sigma,\qquad
                  E(1,1)+g_i-h_i\le\Sigma .
\]
Hence $E(p,1)-E(1,1)\le(p-1)\Sigma$. Interchanging the roles, each increment of the second coefficient now costs at most $E(p,1)+g_i-h_i\le p\Sigma$. This proves the bound $(pq-1)\Sigma$ for $E(p,q)-E(1,1)$.

For the second estimate put $P(n)=H_b(nV-V')-h_j$. Apply \eqref{eq:increment} to the conditionally independent pair $V,-V'$ with $a=n,c=1$. Since $P(1)=g_j$, we obtain $P(n+1)\le P(n)+2g_j$, hence $P(n)\le(2n-1)g_j$. By \eqref{eq:triangle} with intermediate vector $2V''$, $P(2n)\le P(n)+P(2)$. Starting from $P(2)\le3g_j$ or $P(3)\le5g_j$, each further binary digit costs at most $5g_j$ by doubling and possibly adding one. Thus $P(n)\le c_n g_j$ for $n\ge2$.

Using $-pV'$ as intermediate vector for the difference $pU-(-qV)$ in \eqref{eq:triangle} gives
\[
          E(p,q)-E(1,1)\le H_b(qV-pV')-h_j .
\]
For $p,q>1$ the right side is at most $P(q)+P(p)$ by \eqref{eq:triangle} with intermediate vector $V''$. For $p=1<q$ it equals $P(q)$, and for $q=1<p$ it equals $P(p)$. For $p=q=1$ the left side $E(p,q)-E(1,1)$ vanishes, although the right side $P(1)=g_j$ need not vanish. Thus $c_1=0$ works for the positive coefficient increment. Interchanging the two readings gives the same bound with $g_i$, so
\[
             E(p,q)-E(1,1)\le(c_p+c_q)\tau .
\]
Combining the better of the two bounds for this increment with \eqref{eq:sign} and \eqref{eq:remainder} proves \eqref{eq:quant}.
\end{proof}

%% file: sections/references.tex
\section*{Use of AI}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

%% file: main.bbl
\begin{thebibliography}{12}

\bibitem{EW}
M.~Enomoto and Y.~Watatani,
\emph{Relative position of three subspaces in a Hilbert space},
\href{https://doi.org/10.14232/actasm-018-821-x}{Acta Sci. Math. (Szeged) \textbf{85} (2019), 519--537}. \arxiv{1407.6852v2}.

\bibitem{IQS}
G.~Ivanyos, Y.~Qiao and K.~V. Subrahmanyam,
\emph{Non-commutative Edmonds' problem and matrix semi-invariants},
\href{https://doi.org/10.1007/s00037-016-0143-x}{Comput. Complexity \textbf{26} (2017), 717--763}. \arxiv{1508.00690v2}.

\bibitem{KP}
D.~Krithivasan and S.~S. Pradhan,
\emph{Lattices for distributed source coding: Jointly Gaussian sources and reconstruction of a linear function},
\href{https://doi.org/10.1109/TIT.2009.2032853}{IEEE Trans. Inform. Theory \textbf{55} (2009), 5628--5651}. \arxiv{0707.3461v1}.

\bibitem{LK}
S.~Li and H.~Kim,
\emph{Minimum rate for partially observable linear systems with side information: LQG plants and Gaussian-Markov sources},
\arxiv{2608.26917v4}, 2026.

\bibitem{LTK}
S.~Li, T.~Tanaka and H.~Kim,
\emph{Rate lower bounds for multi-sensor networked control and their application to decoder side information},
\arxiv{2607.04172v3}, 2026.

\bibitem{MK}
M.~Madiman and I.~Kontoyiannis,
\emph{Entropy bounds on abelian groups and the Ruzsa divergence},
\href{https://doi.org/10.1109/TIT.2016.2620470}{IEEE Trans. Inform. Theory \textbf{64} (2018), 77--92}. \arxiv{1508.04089v2}.

\bibitem{MW}
A.~V. Makkuva and Y.~Wu,
\emph{Equivalence of additive-combinatorial linear inequalities for Shannon entropy and differential entropy},
\arxiv{1601.07498v2}, 2016.

\bibitem{MGV}
V.~Misra, V.~K. Goyal and L.~R. Varshney,
\emph{Distributed scalar quantization for computing: High-resolution analysis and extensions},
\href{https://doi.org/10.1109/TIT.2011.2158882}{IEEE Trans. Inform. Theory \textbf{57} (2011), 5298--5325}. \arxiv{0811.3617v3}.

\bibitem{Sun}
H.~Sun,
\emph{Capacity meets the four subspace problem: Distributed linear computation and the cross-ratio},
\arxiv{2610.42023v1}, 2026.

\bibitem{SunGeo}
H.~Sun,
\emph{Capacity of generic symmetric distributed linear computation: The geometry of relations},
\arxiv{2611.09636v1}, 2026.

\bibitem{Tao}
T.~Tao,
\emph{Sumset and inverse sumset theory for Shannon entropy},
\href{https://doi.org/10.1017/S0963548309990642}{Combin. Probab. Comput. \textbf{19} (2010), 603--639}. \arxiv{0906.4387v5}.

\bibitem{WSV}
Y.~Wu, S.~Shamai (Shitz) and S.~Verd\'u,
\emph{Information dimension and the degrees of freedom of the interference channel},
\href{https://doi.org/10.1109/TIT.2014.2366238}{IEEE Trans. Inform. Theory \textbf{61} (2015), 256--279}.
\end{thebibliography}
